\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\soft}{\widetilde O}
\newcommand{\F}{\mathbb F_3}
\newcommand{\Q}{\mathbb Q}
\newcommand{\sq}{\mathcal P}
\newcommand{\Om}{\omega_{\Q}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\capn}{\mu}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}\textbf{Input:}& #2\\
  \textbf{Task:}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\title{Induced $C_4$ detection faster than matrix multiplication}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={Induced C4 detection faster than matrix multiplication}}
\begin{document}
\maketitle
\begin{abstract}
We improve the randomized running time for finding an induced $C_4$ in an
$n$-vertex graph from $n^{\omega+o(1)}$ to $O(n^{9/4-10^{-15}})$, where
$\omega=9/4$ is the matrix multiplication exponent.
We also give a randomized combinatorial algorithm running in $\soft(n^{5/2})$
time, improving on the exponent of the deterministic $\soft(n^{17/6})$ bound.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.3 Astra generated and simplified the proof of Theorem~\ref{thm:main} and wrote this manuscript.

\section{Introduction}

An \emph{induced $C_4$} consists of four vertices whose induced subgraph is a cycle.
A graph contains an induced $C_4$ if and only if two nonadjacent
vertices have two nonadjacent common neighbors.
\boxproblem{Induced $C_4$ detection}
{A simple undirected graph $G=(V,E)$ on $n$ vertices.}
{Return four vertices in cyclic order forming an induced $C_4$, or report that none exists.}

We use a word RAM with $O(\log n)$-bit words and independent fair bits.
We allow an adjacency matrix, adjacency lists, or an edge list with word-sized vertex identifiers.
We suppress polylogarithmic factors in $n$ with $\soft$.

\begin{restatable}{theorem}{mainresult}\label{thm:main}
Induced $C_4$ detection admits a randomized algorithm running in $O(n^{9/4-10^{-15}})$ time
and a randomized combinatorial algorithm running in $\soft(n^{5/2})$ time.
Both bounds hold on every run. Each algorithm returns an induced $C_4$ with probability
at least $2/3$ whenever one exists and never returns an incorrect cycle.
\end{restatable}
We prove \cref{thm:main} in \cref{sec:finish}.

Eschen, Ho\`ang, Spinrad, and Sritharan~\cite[Section~1]{ehss} asked whether
one can recognize induced-$C_4$-free graphs faster than matrix multiplication
or reduce triangle-free graph recognition to this problem.
Vassilevska Williams, Wang, Williams, and Yu~\cite[Theorem~1.1]{four}
gave a randomized algorithm for finding an induced $C_4$ in matrix
multiplication time. OpenAI~\cite[Theorem~1.1]{omega} proved that the
exponent $\omega$ of square matrix multiplication by formal arithmetic
circuits over any field is $9/4$.
The first algorithm in \cref{thm:main} answers the recognition question
for randomized algorithms by achieving an exponent strictly below $\omega$.
The comparison is with the arithmetic exponent and uses no word RAM lower bound.

\paragraph{Four-vertex patterns.}
For every fixed graph $H$ containing a triangle, the reduction of
Dalirrooyfard, Vuong, and Vassilevska Williams~\cite[Theorem~1.1]{dvw}
maps a graph with a triangle to a graph with an induced copy of $H$,
and a triangle-free graph to one with no copy of $H$ even as a subgraph.
By complementation, triangle detection also reduces to induced $H$
detection if $H$ contains three pairwise nonadjacent vertices.
Among four-vertex graphs, only the path $P_4$, the cycle $C_4$, and
two disjoint edges satisfy neither condition. Indeed, in the absence of
both a triangle and an independent triple, every vertex has degree one
or two.
Corneil, Perl, and Stewart~\cite{cps} gave a linear-time recognition
algorithm for cographs, the graphs with no induced $P_4$.
Since the complement of $C_4$ consists of two disjoint edges, we can
also find an induced matching of size two within the time bounds of
\cref{thm:main} by complementing the input graph.

\paragraph{Combinatorial and restricted algorithms.}
Abboud, Akmal, and Fischer~\cite[Theorem~1]{aaf} gave the first truly
subcubic combinatorial algorithm for induced $C_4$ detection.
Their deterministic algorithm takes $\soft(n^{17/6})$ time.
Our second algorithm reduces the exponent to $5/2$ using randomization.
Abboud, Akmal, and Fischer~\cite[Open Problem~1]{aaf} asked whether
quadratic time is possible. \Cref{thm:main} leaves this question open.

Earlier, Kowaluk and Lingas~\cite{kl} gave a deterministic algorithm
taking $O(n^{2.5719})$ time on graphs of bounded clique number.
Censor-Hillel, Even, Vassilevska Williams, and Wallheimer~\cite[Theorem~6.9
of the full version]{ceww} gave a bound in terms of the number $t_r$ of
induced four-cycles for which no edge lies in a clique of size $r$.
For $t_r\ge r\ge3$, their randomized algorithm takes, up to logarithmic
factors, the time to multiply an $n\times n$ matrix by an
$n\times\lceil n\sqrt{r/t_r}\rceil$ matrix. The running times in
\cref{thm:main} depend only on $n$, even for graphs with large cliques
and a single induced $C_4$.

\paragraph{Sparse graphs.}
For an input list of $m$ edges, Vassilevska Williams, Wang, Williams,
and Yu~\cite[Corollary~4.1]{four} gave a randomized bound of
$m^{(4\omega-1)/(2\omega+1)+o(1)}=m^{16/11+o(1)}$ for $\omega=9/4$.
Dalirrooyfard and Vassilevska Williams~\cite[Theorem~2.4]{dw} reduced
detecting a four-vertex clique in a 3-uniform hypergraph to induced
$C_4$ detection on $n$-vertex graphs with $O(n^{3/2})$ edges.
Their conditional lower bounds of $n^{2-o(1)}$ and $m^{4/3-o(1)}$
assumed that detecting such a hyperclique on $N$ vertices requires
$N^{4-o(1)}$ time. Fischer~\cite[Theorem~1.1]{fischer} and
Chan, Itakura, Ma, and Yu~\cite[Theorem~2.8]{cimy} subsequently gave
truly subquartic algorithms for this hyperclique problem, refuting
the assumption.

\paragraph{Counting.}
Kloks, Kratsch, and M\"uller~\cite[Theorem~8]{kkm} showed that an
algorithm counting induced four-cycles exactly yields an algorithm counting
four-cliques with only an additive matrix multiplication cost.
For detection, we evaluate a polynomial over $\F$ with a distinct
monomial for each induced four-cycle. This lets us find a cycle even
when the number of induced four-cycles is a multiple of three.

\section{A polynomial for induced four-cycles}\label{sec:poly}

We derive a formula for counting induced four-cycles across a partition of $V$.
The distinction between adjacent and nonadjacent pairs in the formula will
allow us to avoid computing a full matrix product.

Let $A$ be the adjacency matrix of $G$, with zero diagonal.
We number the vertices from $1$ to $n$, retaining their original identifiers.
Sorting identifiers and building $A$ and the adjacency lists takes $\soft(n^2)$ time.
We use $uv$ for an unordered pair and $(u,v)$ for an ordered pair.
A \emph{nonedge} is an unordered pair of distinct nonadjacent vertices.
For $X\subseteq V$, let $E(X)$ and $\overline E(X)$ be the edges and nonedges in $X$.
For each $v\in V$, let $N(v)$ and $N[v]$ be the open and closed neighborhoods of $v$.
For distinct $u,v\in V$, we say that $u$ \emph{sees} $v$ if $uv\in E$
and \emph{misses} $v$ otherwise.
For each $X\subseteq V$ and $v\in V$, define $N_X(v):=N(v)\cap X$ and $d_X(v):=|N_X(v)|$.
For each $X,Y\subseteq V$, let $A_{X,Y}$ be the submatrix of $A$ with
rows in $X$ and columns in $Y$, and define $A_X:=A_{X,X}$.

For each $v\in V$, let $x_v$ be an indeterminate over $\F$.
For each $X\subseteq V$, define the polynomials
\[
 \sq(X):=\sum_{\substack{Q\subseteq X\\G[Q]\simeq C_4}}\prod_{v\in Q}x_v,
 \qquad \wt(X):=\sum_{v\in X}x_v,\qquad
 f(X):=\sum_{uv\in\overline E(X)}(x_u\cdot x_v).
\]
The polynomial $\sq(X)$ is the induced subgraph isomorphism polynomial
of Bl\"aser, Komarath, and Sreenivasaiah~\cite[Equation~(2)]{bks}
for $C_4$, with edge variables set according to $G[X]$ and coefficients
reduced modulo three.
A cycle on four vertices contributes a monomial to $\sq(X)$ precisely
when all four vertices lie in $X$ and neither diagonal is present.
Using a different variable for each vertex keeps distinct four-sets
separate even when their number is divisible by three.
For each $X\subseteq V$, define $W_X:=\diag(x_v:v\in X)$.

Let $X,Y,Z\subseteq V$, and define $M:=A_{X,Y}W_Y A_{Y,Z}$
and $M^{(2)}:=A_{X,Y}W_Y^2 A_{Y,Z}$.
For each $u\in X$ and $v\in Z$, define $b_{uv}(M):=M_{uv}^2-M^{(2)}_{uv}$.
To interpret $b_{uv}(M)$, let $H:=N_Y(u)\cap N_Y(v)$. Then
\[
 b_{uv}(M)=\Bigl(\sum_{y\in H}x_y\Bigr)^2-\sum_{y\in H}x_y^2
 =\sum_{\substack{y,z\in H\\y\ne z}}(x_y\cdot x_z)
 =2\sum_{\substack{y,z\in H\\y<z}}(x_y\cdot x_z).
\]
Indeed, the two factors of $M_{uv}$ choose an ordered pair $(y,z)$,
and $M^{(2)}_{uv}$ removes exactly the choices with $y=z$.
Thus $b_{uv}(M)/2$ counts unordered pairs of distinct common neighbors in $Y$.

\subsection{Separating the five placements}

Let $R,C\subseteq V$ be disjoint. We express $\sq(R\cup C)$ in terms of six products.
We will use different ways of computing the entries of each product.
Define
\begin{equation}\label{eq:blocks}
\begin{array}{lll}
 M_R:=A_R W_R A_R, & Y:=A_R W_R A_{R,C}, & Z:=A_{C,R}W_R A_{R,C},\\
 M_C:=A_C W_C A_C, & L:=A_{R,C}W_C A_C, & W:=A_{R,C}W_C A_{C,R}.
\end{array}
\end{equation}
For each $a\in R$, let $S_a:=N_C(a)$, $\sigma_a:=\wt(S_a)$ and $h_a:=\wt(N_R(a))$.
For each $a\in R$ and $u\in C$, let $T_{au}:=\wt(S_a\setminus N[u])$.
Since $L_{au}=\wt(S_a\cap N(u))$, we have
\[
 T_{au}=
 \begin{cases}
 \sigma_a-L_{au} & u\notin S_a,\\
 \sigma_a-L_{au}-x_u & u\in S_a.
 \end{cases}
\]
Each nonedge in $S_a$ is counted once at each endpoint, so
$f(S_a)=\frac12\sum_{u\in S_a}(x_u\cdot T_{au})$.

We next account for induced cycles containing an edge $ab\in E(R)$
and two vertices of $C$. Let $(a,b)$ be an orientation of $ab$.
Define $I:=S_a\cap S_b$, $X:=S_a\setminus S_b$, and $X':=S_b\setminus S_a$.
For $u,v\in C$, the sequence $a,b,v,u$ induces a cycle precisely when
$u\in X$, $v\in X'$, and $uv\in E$. A nonedge
$uv\in\overline E(I)$ gives a diamond on $\{a,b,u,v\}$.
To distinguish the two contributions using \cref{eq:blocks}, define
\begin{equation}\label{eq:correction}
\begin{aligned}
 U_{ab}&:=\sum_{u\in X'}(x_u\cdot T_{bu}),&
 V_{ab}&:=\sum_{u\in X'}(x_u\cdot T_{au}),\\
 F_{ab}&:=f(S_b)-\tfrac12\bigl(U_{ab}+V_{ab}
             -(\sigma_a-W_{ab})(\sigma_b-W_{ab})\bigr).
\end{aligned}
\end{equation}
Let $p$ and $z$ be the sums of $x_u x_v$ over nonedges $uv$ joining
$I$ to $X'$ and $X$ to $X'$, respectively. In $U_{ab}$, a nonedge in
$X'$ has two choices of $u$, whereas a nonedge joining $I$ to $X'$
has one. In $V_{ab}$, the endpoint other than $u$ belongs to $I$ or $X$.
Hence $U_{ab}=2f(X')+p$ and $V_{ab}=p+z$.
Since $S_b=I\mathbin{\dot\cup}X'$ and $W_{ab}=\wt(I)$, we obtain
\begin{equation}\label{eq:symmetric}
\begin{aligned}
 F_{ab}
 &=f(I)+f(X')+p-\tfrac12\bigl(2f(X')+2p+z-\wt(X)\wt(X')\bigr)\\
 &=f(I)+\tfrac12\bigl(\wt(X)\wt(X')-z\bigr)\\
 &=f(I)+\tfrac12\sum_{\substack{u\in X,\ v\in X'\\uv\in E}}(x_u\cdot x_v).
\end{aligned}
\end{equation}
In particular, interchanging $a$ and $b$ exchanges $X$ and $X'$ and
preserves $I$, so $F_{ab}=F_{ba}$.

For each $i\in\{0,\ldots,4\}$, let $p_i$ be the sum of monomials of $\sq(R\cup C)$
with exactly $i$ vertices in $C$. We first determine which product entries suffice
for the five polynomials $p_i$.

\begin{lemma}\label{lem:poly}
For $D\in\{R,C\}$ the polynomial $\sq(D)$ satisfies
\begin{equation}\label{eq:unsplit}
 \sq(D)=\sum_{\substack{u,v\in D\\u<v}}
 \bigl((1-2A_{uv})\cdot x_u\cdot x_v\cdot b_{uv}(M_D)\bigr).
\end{equation}
We have $p_0=\sq(R)$, $p_4=\sq(C)$, and
\begin{align}
 p_1&=\tfrac12\sum_{\substack{a\in R,\ u\in C\\au\notin E}}
 (x_a\cdot x_u\cdot b_{au}(Y))
 -\sum_{ab\in E(R)}(x_a\cdot x_b\cdot W_{ab}\cdot (M_R)_{ab}),\label{eq:p1}\\
 p_2&=\tfrac12\sum_{uv\in\overline E(C)}(x_u\cdot x_v\cdot b_{uv}(Z))
 -\sum_{ab\in E(R)}(x_a\cdot x_b\cdot F_{ab}),\label{eq:p2}\\
 p_3&=\sum_{uv\in\overline E(C)}(x_u\cdot x_v\cdot (M_C)_{uv}\cdot Z_{uv})
 -\tfrac12\sum_{a\in R}\Bigl(x_a\cdot\sum_{u\in S_a}(x_u\cdot b_{au}(L))\Bigr).\label{eq:p3}
\end{align}
\end{lemma}
\begin{proof}
Let $Q\subseteq R\cup C$ have size four. We compute the coefficient of
$\prod_{v\in Q}x_v$ in each applicable identity. A common neighbor of
two vertices differs from both endpoints. Moreover, two middle vertices
in a term of \cref{eq:unsplit,eq:p1,eq:p2,eq:p3} either belong to
disjoint sets or are distinct by the expansion of $b_{uv}$, $f$, or
\cref{eq:symmetric}. Thus only squarefree monomials occur.

First suppose that $Q\subseteq D$ for $D\in\{R,C\}$. We use the
modulo-three argument of Vassilevska Williams, Wang, Williams, and
Yu~\cite[Section~3]{four}. For each pair $uv$ in $Q$, the factor
$b_{uv}(M_D)$ contributes $2$ exactly when both vertices of
$Q\setminus\{u,v\}$ are common neighbors of $u,v$.
Hence $G[Q]$ must contain a spanning cycle. If $G[Q]\simeq C_4$, either
diagonal can serve as $uv$, giving coefficient $2+2=1$ in $\F$.
If $G[Q]$ is a diamond, the missing edge and the edge joining the two
vertices of degree three give $2-2=0$. If $G[Q]\simeq K_4$, all six
pairs qualify, giving $6(-2)=0$. This proves \cref{eq:unsplit},
and the definitions give $p_0=\sq(R)$ and $p_4=\sq(C)$.

Suppose next that $Q\cap C=\{u\}$. In \cref{eq:p1}, choosing $a$
with $au\notin E$ and expanding $b_{au}(Y)/2$ requires the two
vertices of $Q\setminus\{a,u\}$ to be adjacent to both $a$ and $u$.
If $G[Q\cap R]$ is not a triangle, the two vertices must be nonadjacent.
Thus $G[Q]$ is an induced cycle, and conversely the vertex opposite $u$
determines $a$ uniquely in every such cycle.
For $ab\in E(R)$, the product $W_{ab}(M_R)_{ab}$ chooses $u$ adjacent
to $a,b$ and a third vertex completing a triangle with $ab$ in $R$.
Consequently the subtraction in \cref{eq:p1} only affects triangles in $R$.
If $G[Q\cap R]$ is a triangle and $t:=d_{Q\cap R}(u)$, there are
$\binom t2$ choices of $ab$ for $W_{ab}(M_R)_{ab}$. The contribution
from $b_{au}(Y)/2$ is one for $t=2$ and zero otherwise. Since
$\binom32=0$ in $\F$, the coefficient vanishes for every $t$.

Now suppose that $Q\cap R=\{a,b\}$ and $Q\cap C=\{u,v\}$.
In \cref{eq:p2}, the term with $b_{uv}(Z)/2$ contributes one exactly
when $uv\in\overline E(C)$ and $u,v\in S_a\cap S_b$.
For $ab\notin E$, we have $G[Q]\simeq C_4$ precisely when
$uv\in\overline E(C)$ and $u,v\in S_a\cap S_b$.
For $ab\in E$, the contribution from $f(I)$ in \cref{eq:symmetric}
cancels the contribution from $b_{uv}(Z)/2$. By \cref{eq:symmetric}
the coefficient is then $-1/2=1$ in $\F$ if $uv$ joins $X$ to $X'$
and $uv\in E$, and zero otherwise. Exactly the cycles containing $ab$
satisfy the condition on $uv$.

Finally suppose that $Q\cap R=\{a\}$. In \cref{eq:p3}, expanding
$(M_C)_{uv}Z_{uv}$ for a nonedge $uv$ in $Q\cap C$ selects the third
vertex $w\in Q\cap C$ and $a$ as common neighbors of $u,v$.
Thus $G[Q\cap C]$ is the path $u,w,v$, which determines $uv$ uniquely.
If $aw\notin E$, we obtain an induced cycle, and every induced cycle on
$Q$ determines $a,w$ and the opposite pair $uv$. If $aw\in E$, then $Q\cap C\subseteq S_a$.
For the subtraction in \cref{eq:p3}, a choice of $w\in S_a$ and
a pair from $b_{aw}(L)/2$ requires $Q\cap C\subseteq S_a$ and
$d_{Q\cap C}(w)=2$. A path $G[Q\cap C]$ has one such center $w$,
canceling the contribution with $aw\in E$. A triangle has three
choices of $w$, giving zero in $\F$, and no other graph on three
vertices has a vertex of degree two.
\end{proof}

\subsection{The entries on edges}

We show how to eliminate individual values of $U_{ab}$ and $V_{ab}$
from the evaluation of $p_2$. Let $\vec E(R)$ consist of both
orientations of each $ab\in E(R)$. By \cref{eq:symmetric},
$\sum_{ab\in E(R)}(x_a\cdot x_b\cdot F_{ab})$ equals half the corresponding
sum over $(a,b)\in\vec E(R)$. Thus we may sum the terms of
\cref{eq:correction} separately over $\vec E(R)$.

Let $D\subseteq C$. For each $(a,b)\in\vec E(R)$, define $U_{ab}(D)$
and $V_{ab}(D)$ by restricting the sums in \cref{eq:correction} to
$u\in D$. For fixed $b\in R$ and $u\in S_b\cap D$, the condition
$u\notin S_a$ restricts $a$ to $N_R(b)\setminus N(u)$. Hence
\begin{equation}\label{eq:usum}
\begin{aligned}
 \sum_{(a,b)\in\vec E(R)}(x_a\cdot x_b\cdot U_{ab}(D))
 &=\sum_{b\in R}\sum_{u\in S_b\cap D}
 \Bigl(x_b\cdot x_u\cdot T_{bu}\cdot\sum_{a\in N_R(b)\setminus N(u)}x_a\Bigr)\\
 &=\sum_{b\in R}\sum_{u\in S_b\cap D}
 (x_b\cdot x_u\cdot T_{bu}\cdot(h_b-Y_{bu})).
\end{aligned}
\end{equation}
Conversely, for fixed $a\in R$ and $u\in D\setminus S_a$, the condition
$u\in S_b$ restricts $b$ to $N_R(a)\cap N(u)$. Thus
\begin{equation}\label{eq:vsum}
\begin{aligned}
 \sum_{(a,b)\in\vec E(R)}(x_a\cdot x_b\cdot V_{ab}(D))
 &=\sum_{a\in R}\sum_{u\in D\setminus S_a}
 \Bigl(x_a\cdot x_u\cdot T_{au}\cdot\sum_{b\in N_R(a)\cap N(u)}x_b\Bigr)\\
 &=\sum_{a\in R}\sum_{u\in D\setminus S_a}
 (x_a\cdot x_u\cdot T_{au}\cdot Y_{au}).
\end{aligned}
\end{equation}

We can now specify the entries needed to extend an evaluation of
$\sq(R)$ to $\sq(R\cup C)$. By \cref{eq:unsplit,eq:p1,eq:p2,eq:p3}
we need $M_C,L$ in full, $M_R,W$ on $E(R)$, $Z$ on $\overline E(C)$,
and $Y$ on nonedges between $R$ and $C$. We also use squared weights
wherever $b_{uv}$ occurs. In particular, \cref{eq:vsum} with $D=C$
requires only nonedge entries of $Y$. For \cref{eq:usum}, we may use
$Y_{bu}$ on edges $bu$ with $u\in D$ and enumerate
$(S_b\setminus S_a)\cap(C\setminus D)$ for the contribution from
$U_{ab}(C\setminus D)$.

\subsection{Choosing the partition}

We explain how the entries required in \cref{lem:poly} guide the
choice of $R,C$. Gy\'arf\'as, Hubenko, and Solymosi~\cite[Theorem~1]{ghs} proved that
every $n$-vertex graph of average degree $d$ with no induced $C_4$
contains a clique of size at least $d^2/(10n)$.
Abboud, Akmal, and Fischer~\cite[Lemma~3]{aaf} gave an algorithm that,
for a parameter $\Delta\ge1$, finds an induced $C_4$ or partitions
the graph into cliques of size $\Theta(\Delta)$ and a residual set
inducing $O(n^{3/2}\sqrt{\Delta})$ edges in $O(n^3/\Delta)$ time.
For the products in \cref{eq:blocks}, we control how many common
neighbors of each nonedge lie in the residual set, even if both endpoints
have already been removed.

To see the tradeoff, suppose we start with $R=V$ and $C=\varnothing$.
For a nonedge $ab$, let $K:=N(a)\cap N(b)\cap R$. If $K$ contains
a nonedge $uv$, then $a,u,b,v$ induce a cycle. Otherwise $K$ is a
clique and we may move $K$ from $R$ to $C$.
If we remove only cliques of size $\Omega(r)$, then $C$ is partitioned
into $O(n/r)$ cliques. If also $|N(a)\cap N(b)\cap R|\le r$ for every
nonedge $ab$ at termination, there are at most $n^2r$ induced paths
of length two with center in $R$. In \cref{sec:paths,sec:sample}
we show how to obtain both guarantees by listing paths with sampled
centers. In \cref{sec:combinatorial} we then evaluate $\sq(V)$ for
$r=\lceil\sqrt n\rceil$.

For the faster algorithm, \cref{sec:levels} groups the removed cliques
by size and bounds the degrees between groups outside an exceptional
set. In \cref{sec:products,sec:critical} we use the degree bounds to
compute weighted common-neighbor sums on nonedges. In \cref{sec:combine}
we apply \cref{lem:poly} twice, using the edge entries of $M_R$
to extend an evaluation of $\sq(R)$ to $\sq(R\cup C)$ even when
many edges join $R$ to $C$.

\section{Listing induced paths with prescribed centers}\label{sec:paths}

For $S\subseteq V$ we want all pairs $(u,ab)$ in which $u\in S$,
$ab\in\overline E(V)$, and $u\in N(a)\cap N(b)$.
We call $(u,ab)$ a \emph{wedge} with center $u$.
We will pay for wedges centered in $S$ only. Throughout the paper a subroutine
may terminate the entire algorithm by returning an induced $C_4$.
We check the six adjacencies in $A$ before returning any cycle.

\subsection{Comparing neighborhoods in a clique}

We first give a way to compare closed neighborhoods in a clique $F$.
For each $v\in V$, define $D_v:=N[v]\cap F$. Let $uv\in E$.
If $u\in F$ or $v\in F$, then $D_u=F$ or $D_v=F$, respectively.
Otherwise, for $a\in D_u\setminus D_v$ and $b\in D_v\setminus D_u$,
the vertices $u,a,b,v$ induce a cycle. It therefore suffices to test
inclusion in the direction prescribed by $|D_u|$ and $|D_v|$.

We describe the representation of subsets of $F$ used for the inclusion
tests. We order $F$ by vertex number and pad the incidence vector of
each subset with zeros to the next power of two. We recursively bisect
the coordinate interval down to singletons. For each interval, we
assign the same identifier to two restrictions if and only if the
restrictions agree. At a leaf the identifier is the bit. At an internal
node we use a balanced dictionary keyed by the interval and the two
child identifiers. We also store the number of ones with each identifier.

Thus building a tree takes $\soft(|F|)$ time, and changing one bit
takes $\soft(1)$ time along the path to the root. To report differences
between two sets, we descend in parallel, skipping intervals with equal
identifiers. Reporting $s$ differences takes $O((s+1)\log n)$ node visits,
even if we stop early. Indeed, every visited node is on or adjacent to
a path to a reported leaf or to the next differing leaf.

The next lemma bounds the total cost of certifying inclusions in $F$
for a prescribed list of edges.
\begin{lemma}\label{lem:compare}
Let $F$ be a nonempty clique and let $e_1,\ldots,e_q$ be edges of $G$.
In deterministic combinatorial time $\soft(n|F|+q)$ we can certify
that $D_u$ and $D_v$ are comparable by inclusion for each $uv$ in
$e_1,\ldots,e_q$, or find an induced $C_4$.
\end{lemma}
\begin{proof}
We build the trees for all $D_v$ and omit edges incident with $F$.
We order $V\setminus F$ by increasing $|D_v|$, breaking ties by vertex
number. Within this proof we identify a vertex with its rank in this
order. We orient each edge from its smaller to its larger endpoint
and process the edges in nondecreasing order of the larger endpoint.

For each $x\notin F$ and $c\in F$, we maintain a cell indexed by
$(x,c)$, initially empty. A stored vertex $w$ certifies that $x<w$,
$xw\in E$, $D_x\subseteq D_w$, and $c\in D_w\setminus D_x$.
We show how to certify $D_x\subseteq D_v$ for an edge $xv$ with $x<v$.

We traverse $D_x\triangle D_v$. If we reach $c\in D_x\setminus D_v$,
then $|D_x|\le |D_v|$ implies $D_v\setminus D_x\ne\varnothing$.
We find $c'\in D_v\setminus D_x$ by a scan of $F$ and return $x,c,c',v$.
For $c\in D_v\setminus D_x$, we inspect $(x,c)$. If $(x,c)$ is empty,
we reserve $(x,c)$ for $v$ and continue. If the traversal ends without
encountering a filled cell or a member of $D_x\setminus D_v$, we have
certified $D_x\subseteq D_v$.

Suppose instead that $(x,c)$ stores $w$. By the processing order,
$w\le v$. If $w=v$, we already have $D_x\subseteq D_v$. If $w<v$
and $wv\notin E$, we return $x,w,c,v$. Indeed, $xw,xv,wc,vc\in E$
and $xc,wv\notin E$. Finally, if $w<v$ and $wv\in E$, we recursively
test $D_w\subseteq D_v$. Success gives $D_x\subseteq D_w\subseteq D_v$,
so we replace $w$ by $v$ in $(x,c)$ and end the traversal.
We fill all cells reserved by the call on $(x,v)$ only upon success.
Since the source rank increases in every recursive call, a descendant
cannot inspect a reservation of an ancestor. Thus induction on the
completed calls proves the stated invariant for $(x,c)$.

We bound the number of differences inspected. There are at most
$n|F|$ reservations. For a recursive call from $(x,v)$ to $(w,v)$
with $v-w\ge w-x$, success increases the rank difference in $(x,c)$
from $w-x$ to $v-x\ge2(w-x)$. Since the stored difference never
decreases and is at most $n$, there are $O(n|F|\log n)$ such successful
calls. If $v-w<w-x$, then $v-w<(v-x)/2$. Since the distance to $v$
decreases at every recursion, at most $O(\log n)$ calls per listed
edge satisfy $v-w<w-x$. A hit with $w=v$ ends the recursion.
Finally, the search that returns a cycle makes at most $n$ recursive
calls and at most one scan of $F$. Including the tree traversals,
the total time is $\soft(n|F|+q)$.
\end{proof}

\subsection{A matching of nonedges}

We next construct a maximal matching in the complement of each queried
induced subgraph of $G$. We maintain a partition $\mathcal D$ of $V$
into cliques so that we can later compare neighborhoods in the parts
of $\mathcal D$ by \cref{lem:compare}.

\begin{lemma}\label{lem:matching}
Let $Q_1,\ldots,Q_q\subseteq V$ be given one at a time as vertex lists.
In total deterministic combinatorial time $\soft(n^2+nq)$ we can find
an induced $C_4$ or return a maximal matching in $\overline E(Q_i)$
at each query $i$. At the end of query $i$, the unmatched vertices
of $Q_i$ meet $O(\sqrt n)$ parts of $\mathcal D$. Each part of
$\mathcal D$ can only lose vertices after creation, and the sum of the
sizes of all parts at creation is $\soft(n)$.
\end{lemma}
\begin{proof}
Initially $\mathcal D$ consists of singletons. Let $Q$ be the current
query set. We build the matching in $\overline E(Q)$ in passes.
In a pass we visit the parts meeting the unmatched portion of $Q$ in
nondecreasing order of their sizes in $V$. We maintain the set $P$
of unmatched vertices of $Q$ in the parts visited in the pass.
We show that $P$ is a clique, starting with $P=\varnothing$.

Let $D$ be the next part and let $d:=|D|$. If $|P|>4d$, we delete
the members of $P$ from their parts, discard empty parts, and insert $P$
as a new part of $\mathcal D$. We then start a new pass, retaining
all matches already made in $Q$.

Suppose that $|P|\le4d$. We order the vertices $y\in P$ by increasing
$d_D(y)$ and test whether the sets $N_D(y)$ form an inclusion chain.
If $N_D(y)$ and $N_D(y')$ are incomparable, we choose
$z\in N_D(y)\setminus N_D(y')$ and $z'\in N_D(y')\setminus N_D(y)$.
Since $P$ and $D$ are disjoint cliques, $y,z,z',y'$ induce a cycle.

Otherwise we place $P$ in a queue in the chain order. For each unmatched
$z\in D\cap Q$, if the front vertex $y$ exists and $yz\notin E$, we
match $y$ to $z$ and remove $y$ from the queue. If $yz\in E$, then
$z\in N_D(y)\subseteq N_D(y')$ for every $y'$ behind $y$.
Thus each $z$ left unmatched sees every vertex still in the queue,
including when the queue is empty. Since $D$ is a clique, the union
of the final queue and the unmatched vertices in $D\cap Q$ is a clique.
We update $P$ to consist of the queue and the unmatched vertices of $D\cap Q$. At the end of a pass without a
restart, $P$ consists of all unmatched vertices of $Q$, so no nonedge
can be added to the matching.

We now bound the time for testing the chain in $D$. We maintain the
trees of \cref{sec:paths} for $N_D(v)$ for all $v\in V$. In a single
test we traverse the trees for $y\in P$ in queue order, skipping nodes
with no ones and identifiers already visited in the test.
The count of newly visited one-leaves for $y$ equals the number of
coordinates first covered by $N_D(y)$, since a repeated identifier
has the same coordinates and bits. If the chain up to $y$ ends at
$X:=N_D(y)$, then the union up to $y$ equals $X$. Hence the next set
$Y$ extends the chain exactly when $|Y\setminus X|=|Y|-|X|$.
On failure we scan $X,Y$ for witnesses in $X\setminus Y$ and
$Y\setminus X$, using $|X|\le |Y|$.

On an interval of length $l$, a chain has at most $l+1$ distinct
restrictions, since each strict inclusion increases cardinality.
Thus for an array of length $O(d)$ there are $O(d)$ visited identifiers
at each depth, including at most one extra restriction per interval
from a failed test. Including the sort and root visits gives
$\soft(d+|P|)$ time. To maintain the array length, we zero the coordinate
of each departing vertex in all $n$ trees for its old part. Whenever a
part loses more than half of the members present at its last build,
we rebuild on the surviving members. The build sizes for a part of
initial size $d$ therefore sum to at most $2d$.

To bound the number of moves, define
$\Phi:=\sum_{D\in\mathcal D}(|D|\cdot\log_2|D|)$.
At a restart before visiting $D$, every part contributing to $P$ has
size $b\le d$. Removing $x$ vertices from a part of size $b$ decreases
$\Phi$ by at most $x(\log_2 d+1/\ln 2)$, by integrating the derivative
of $t\log_2 t$ on $[b-x,b]$. Hence the net increase in $\Phi$ is at least
\[
 |P|\log_2|P|-|P|(\log_2 d+1/\ln 2)
 =|P|(\log_2(|P|/d)-1/\ln 2)>(2-1/\ln 2)|P|.
\]
Since $0\le\Phi\le n\log_2 n$, at most $O(n\log n)$ vertices move,
counted with multiplicity. Thus all tree builds and updates cost
$\soft(n^2)$ time. In each pass the tests cost $\soft(n)$ in total,
since $|P|\le4d$ whenever we test a part of size $d$. Ordering the
parts and processing the queues also take $\soft(n)$ per pass.
There are $q$ completed passes and $O(n\log n)$ restarts, giving
$\soft(n^2+nq)$ total time.

Finally, let $a:=\lceil\sqrt n\rceil$. In the last pass, just after
visiting the last part of size at most $a$, we have $|P|\le4a+a$.
No later visit adds a vertex from a part of size at most $a$.
Thus at most $5a$ parts of size at most $a$ meet the final $P$, also
when no such part was visited. At most $n/a$ parts have size greater
than $a$, so the final $P$ meets $O(\sqrt n)$ parts.
\end{proof}

\subsection{Reporting wedges}

We combine \cref{lem:compare,lem:matching} to list the wedges centered
in $S$. To apply \cref{lem:compare} across several queries, we represent
the changing parts of $\mathcal D$ by fixed cliques.

\begin{lemma}\label{lem:list}
Let $S\subseteq V$ and let $Z$ be the number of wedges $(u,ab)$
with $u\in S$. We can list all $Z$ wedges or find an induced $C_4$
in deterministic combinatorial time $\soft(n^2+Z)$. For an integer
$B\ge0$, we can stop at $B+1$ distinct reports in time $\soft(n^2+B)$.
\end{lemma}
\begin{proof}
For each $u\in S$, we query $N(u)$ in \cref{lem:matching}. Let $k_u$
be the size of the matching in $\overline E(N(u))$, let $T_u$ be the
set of its endpoints, and define $R_u:=N(u)\setminus T_u$.
Maximality implies that $R_u$ is a clique. Thus any wedge $(u,ab)$
has either both endpoints in $T_u$ or one endpoint in each of $T_u,R_u$.

We first list the wedges with both endpoints in $T_u$ for all $u\in S$.
We report the $k_u$ matched nonedges. For every two matched pairs
$ab,cd$, we test $ac,ad,bc,bd$. If all four pairs are edges, we return
$a,c,b,d$. Otherwise we report a wedge centered at $u$ for each missing
cross pair. Every nonedge in $T_u$ is covered exactly once because the
matches are disjoint. Moreover, every test of two matched pairs gives
at least one report or a cycle. If we finish with $Z_0$ reports, then
$\sum_{u\in S} k_u^2\le 2Z_0$, since $k_u+\binom{k_u}2\ge k_u^2/2$.

To handle pairs between $T_u$ and $R_u$, we record $\mathcal D$ at
the end of each query in $O(n|S|)$ time. For each part $D$ and each
vertex $v$ ever in $D$, the query times with $v\in D$ form an interval,
since $D$ only loses vertices. We build a binary segment tree on
query times. We assign $v$ to the maximal nodes whose intervals lie
in the membership interval of $v$ in $D$. The intervals of the maximal
nodes partition the membership interval, and there are at most two
maximal nodes per depth, one at each boundary.

For each part $D$ and node $t$, let $F_{D,t}$ consist of the vertices
assigned to $t$ for $D$. Each nonempty $F_{D,t}$ is a clique, and
$\sum_{D,t}|F_{D,t}|=\soft(n)$ by \cref{lem:matching}. At a query time,
the sets $F_{D,t}$ on the path to the query partition the current $D$.
Since $R_u$ meets $O(\sqrt n)$ parts, $R_u$ meets $\soft(\sqrt n)$
such cliques at the query for $u$. We can identify the cliques meeting
$R_u$ by scanning the memberships at each query in total time $\soft(n^2)$.

For each $v\in T_u$ and each clique $F:=F_{D,t}$ meeting $R_u$ at the
query for $u$, we request a comparison of $uv$ in $F$. The number of
requests is $\soft(\sum_{u\in S}(k_u\cdot\sqrt n))=\soft(n^2+Z_0)$
by $2k_u\sqrt n\le k_u^2+n$. We group requests by $F$ and apply
\cref{lem:compare}. The preprocessing takes
$\soft(n\sum_{D,t}|F_{D,t}|)=\soft(n^2)$ time.

For a request $(u,v,F)$, we need $(N[u]\setminus N[v])\cap F$.
By comparability, if $|N[u]\cap F|\le |N[v]\cap F|$ the difference
is empty. Otherwise every differing bit belongs to
$(N[u]\setminus N[v])\cap F$. Since $uv\in E$, neither $u$ nor $v$
occurs in the difference. For each reported $z\in R_u$ we output
$(u,vz)$. Every nonedge between $T_u$ and $R_u$ occurs once, since
the cliques at the query partition $V$. For each fixed $u,v$, we
ignore at most $|T_u|=2k_u$ coordinates across the disjoint cliques.
Hence ignored coordinates cost $\soft(\sum_{u\in S}k_u^2)=\soft(Z_0)$.

If we stop during the scan of pairs in $T_u$, the work beyond the
$\soft(n^2)$ preprocessing is linear in the reports so far.
Otherwise $Z_0\le B$ whenever we impose the budget $B$, and the
traversal bound of \cref{sec:paths} gives total time $\soft(n^2+B)$.
Without a budget the same accounting with $B=Z$ gives $\soft(n^2+Z)$.
\end{proof}

\section{Removing cliques at several scales}\label{sec:sample}

We construct a partition of $V$ that bounds the number of wedges
left after we remove cliques. For each $X\subseteq V$, define the
\emph{nonedge codegree} $\capn(X):=\max_{ab\in\overline E(V)}
|N(a)\cap N(b)\cap X|$, with maximum zero if $\overline E(V)=\varnothing$.
In particular, $\capn(X)$ bounds the number of possible centers in $X$
even for a nonedge $ab$ with $a,b\notin X$.

We use the following convention for sampling from a list of length $s>0$.
A \emph{padded draw} uses a uniform index in the least power of two at least $s$.
Indices beyond $s$ yield a null outcome. We specify a common padding length
instead when sampling from lists of different sizes with the same denominator.
Random choices use fresh independent bits unless explicitly reused.
An abort in any subroutine ends the algorithm with a negative answer.

The next lemma removes large cliques while decreasing the nonedge codegree of
the remaining set. All cliques are retained for use in the polynomial.
\begin{lemma}\label{lem:peel}
Let $n\ge4$ and $1\le r\le n$. There is a randomized combinatorial procedure taking
$\soft(n^2)$ time on every run which, with probability at least $1-1/64$,
finds an induced $C_4$ or partitions $V$ into disjoint cliques of size
at least $r/2048$ and a residual set $R$ with $\capn(R)\le r$.
More precisely, it removes cliques in phases at decreasing powers of two
$T$ from $2^{\lceil\log_2 n\rceil}$ through $2^{\lfloor\log_2 r\rfloor}$.
On the same event, if no cycle is returned, at each phase the incoming set
$X$ has $\capn(X)\le 2T$, every clique removed has size between $T/1024$
and $2T$, and the outgoing set $X'$ has $\capn(X')\le T$.
\end{lemma}
\begin{proof}
We give the algorithm for one phase $T$ and then bound the probabilities
of removing a clique of size less than $T/1024$ and of leaving a nonedge
with more than $T$ common neighbors. We start with $X=V$ and use the
output $X'$ of each phase as the input to the next phase.

Let $b:=40\lceil\log_2 n\rceil$, $h:=b^2$, and $p:=\min(1,64h/T)$.
We include each vertex of $X$ independently in a sample $S$ with
probability $p$, which is dyadic since $T$ is a power of two.
By \cref{lem:list} with budget $512hn^2$ we form the lists
$S\cap N(u)\cap N(v)$ for all $uv\in\overline E(V)$.
We abort if the budget is exceeded or any list has more than $512h$ members.

Initially the live set is $X$. We scan $\overline E(V)$ in a fixed
order. At $uv$ let $K$ be the set of live common neighbors of $u,v$.
We obtain $s:=|S\cap K|$ by scanning the list for $uv$.
For $p=1$ we accept $uv$ precisely when $s>T$.
For $p<1$, let $a:=1+1/b$ and define, for each integer $s\ge0$,
\[
 \phi(s):=a^{\min(s,3h)-2h},\qquad
 q(s):=2^{-4b}\left\lfloor 2^{4b}\frac{\phi(s)}{1+\phi(s)}\right\rfloor .
\]
We accept $uv$ with probability $q(s)$ using $4b$ fresh bits.

On rejection we leave the live set unchanged. On acceptance we scan
the rows of $A$ for $u,v$ to obtain $K$. We abort if $|K|<T/1024$.
Otherwise we query $K$ in \cref{lem:matching}. A matched nonedge $xy$
gives the induced cycle $u,x,v,y$. If the matching is empty, maximality
implies that $K$ is a clique. We record $K$ and remove $K$ from the
live set. After the scan we let $X'$ be the set of live vertices.

We first bound the running time on every run. Since $\phi(s)=\phi(3h)$
for $s\ge3h$, we tabulate $q(0),\ldots,q(3h)$ in polylogarithmic time
using rationals of $O(b^2\log b)$ bits. The list limits bound the time
for obtaining all counts $s$ by $\soft(n^2)$ per phase. Across all
phases each acceptance removes at least one vertex or terminates the
algorithm. Hence at most $n+1$ row scans and queries are needed.
Using a single instance of \cref{lem:matching} costs $\soft(n^2)$
in total. Since there are $O(\log n)$ phases, the total time is
$\soft(n^2)$.

For the probability analysis, fix $X$ with $\capn(X)\le2T$.
We analyze a phase in which we omit the aborts and cycle tests and
delete $K$ on every acceptance, even for $K=\varnothing$.
The decisions agree with the algorithm up to the first early exit.
Let $\tau$ be a prefix of the sequence of acceptances and rejections.
Since the order of $\overline E(V)$ is fixed, $\tau$ determines the
live set and the next $K$, independently of how we implement the draws.

For each $uv\in\overline E(V)$ the initial list length $Z$ has mean
$\nu\le2Tp\le128h$. By independence,
$\mathbb E[2^Z]=(1+p)^{|X\cap N(u)\cap N(v)|}\le e^\nu$.
If every list has length at most $512h$, their total length is at most
$512hn^2$. Hence by Markov's inequality the probability of exceeding
either limit is at most $n^2e^{128h}2^{-512h}$. If $p=1$, every
acceptance has $|K|>T$, and a rejection leaves at most $T$ live common
neighbors of $u,v$. Since the live set only shrinks, $\capn(X')\le T$.
We may therefore assume $p<1$.

We next bound the change in rejection probability when we add one
vertex to $S$. For each $s\ge0$, define $F(s):=1-q(s)$,
$H(s):=-\ln F(s)$, and $H_0(s):=\ln(1+\phi(s))$.
Since $a^b\ge2$ and $h=b^2$, we have $q(s)\le2^{-b}$ for $s\le h$
and $F(s)\le2^{-b}+2^{-4b}\le2^{1-b}$ for $s\ge3h$.
Rounding down in $q(s)$ gives
\[
 0\le H_0(s)-H(s)=\ln\bigl((1+\phi(s))F(s)\bigr)
 \le 2^{-4b}(1+\phi(s))\le2^{1-2b},
\]
where $\phi(s)\le a^h\le e^b\le2^{2b}$.
Moreover, $\phi(s+1)\le a\phi(s)$ and $1+at\le(1+t)^a$ for $t\ge0$,
so $H_0(s+1)\le aH_0(s)$. Substituting $a=1+1/b\le2$ yields
\begin{equation}\label{eq:smooth}
 H(s+1)-H(s)\le aH_0(s)-H(s)\le H(s)/b+2^{2-2b}.
\end{equation}

We first bound the probability of accepting $uv$ with $|K|<T/1024$.
Let $\tau$ have positive probability and let $x$ be live after $\tau$.
Condition on the sample bits other than the bit of $x$. Changing the bit
of $x$ from zero to one cannot change any acceptance factor in the
likelihood of $\tau$, since every accepted set was removed and $x$
survived. Each rejection factor involving $x$ changes from $F(s)$ to
$F(s+1)\le F(s)$. Hence the conditional odds for $x\in S$ given $\tau$
and the other bits are at most $p/(1-p)$. By averaging,
$\Pr(x\in S\mid\tau)\le p$ also holds with any subset of the other
bits specified, whenever the conditioning event has positive probability.

For the next live common neighborhood $K$, we expose the bits of $K$
one at a time. At each exposure the conditional expectation of the
factor $2$ for a sampled vertex and $1$ otherwise is at most $1+p$.
Thus for $|K|<T/1024$ we obtain
\[
 \Pr(|S\cap K|\ge h\mid\tau)
 \le 2^{-h}\mathbb E[2^{|S\cap K|}\mid\tau]
 \le 2^{-h}(1+p)^{|K|}\le 2^{-h}e^{h/16}.
\]
For $|S\cap K|<h$, we have $q(|S\cap K|)\le2^{-b}$. Summing over
the scan bounds the probability of any undersized acceptance by
$n^2(e^{h/16}2^{-h}+2^{-b})$.

We next bound the probability that $\capn(X')>T$. We first fix $S$.
For each $x\in X$, let $D_x$ denote the sum of $H(s)$ over rejections
so far with $x\in K$. Define $M_x$ to be $\exp(D_x)$ while $x$ is live
and zero after removal. Initially $M_x=1$. At a test involving a live
$x\in K$, acceptance sets $M_x$ to zero and rejection multiplies $M_x$
by $\exp(H(s))=1/F(s)$. Thus the conditional expectation after the test
is $F(s)M_x/F(s)=M_x$, and all other tests preserve $M_x$.
It follows that $\mathbb E[M_x\mid S]=1$ after the scan.
Let $\mathcal B$ be the event that some $x\in X'$ has $D_x>b$.
By Markov's inequality and a union bound, $\Pr(\mathcal B\mid S)\le ne^{-b}$,
so $\Pr(\mathcal B)\le ne^{-b}$.

Fix $uv\in\overline E(V)$ and let $K':=X'\cap N(u)\cap N(v)$.
For each integer $j\ge0$, define $P_j:=\Pr(|K'|>T,\ |S\cap K'|=j)$.
We compare the joint probabilities of a sample $S$ and a complete
decision sequence $\tau$ before and after adding one survivor to $S$.
Let $j<4h$, and fix $(S,\tau)$ counted by $P_j$ outside $\mathcal B$.
For each $x\in K'\setminus S$, the pair $(S\cup\{x\},\tau)$ has the
same $K'$ because we keep $\tau$ fixed. No acceptance factor changes.
For each rejection involving $x$, the ratio of the new factor to the
old is $\exp(H(s)-H(s+1))$. Multiplication over at most $n^2$ tests
and \cref{eq:smooth} give
\[
 \frac{\Pr(S\cup\{x\},\tau)}{\Pr(S,\tau)}
 \ge \frac p{1-p}\exp\bigl(-D_x/b-n^2 2^{2-2b}\bigr)\ge p/8,
\]
where $D_x\le b$ and $n^2 2^{2-2b}\le1$.

There are at least $T-j$ choices of $x$ for each $(S,\tau)$.
Conversely, a pair counted by $P_{j+1}$ has at most $j+1$ preimages,
since the added vertex belongs to the final sampled members of $K'$.
Allowing images in $\mathcal B$, we obtain
\[
 \tfrac p8(T-j)(P_j-\Pr(\mathcal B))\le(j+1)P_{j+1},
 \qquad P_j\le ne^{-b}+\frac{8(j+1)}{(T-j)p}P_{j+1}
 \le ne^{-b}+\tfrac23P_{j+1}.
\]
Indeed, $j+1\le4h$ and $(T-j)p\ge64h-4h$.
Iterating at least $h$ times for $j<3h$ gives
$P_j\le3ne^{-b}+(2/3)^h$.
If $|K'|>T$ and $|S\cap K'|\ge3h$, then $uv$ was rejected when
$s\ge3h$, since an acceptance would have deleted $K'$.
Conditioning on $S$ and the prefix before testing $uv$ bounds the
probability of such a rejection by $2^{1-b}$. Summing over $j<3h$
and over all $uv$ gives
$\Pr(\capn(X')>T)\le n^2(3h(3ne^{-b}+(2/3)^h)+2^{1-b})$.

Finally, $\capn(V)\le2T$ at the first phase. Since successive values
of $T$ halve, $\capn(X')\le T$ supplies the hypothesis for the next
phase. Each of $e^{-b},2^{-b},(2/3)^h,e^{h/16}2^{-h},e^{128h}2^{-512h}$
is at most $n^{-40}$. With $h\le1600n^2$ and at most $n$ phases, the
sum of the conditional failure bounds is at most
$n^3(5+4800n^2(3n+1))n^{-40}<1/64$.
On success every removed clique $K$ has $T/1024\le |K|\le\capn(X)\le2T$.
The last value $T=2^{\lfloor\log_2 r\rfloor}$ satisfies $r/2<T\le r$,
so $|K|\ge r/2048$ throughout and $\capn(R)\le r$ at termination.
\end{proof}

\section{Computing weighted sums in cliques}\label{sec:bags}

We show how to compute weighted sums of common neighbors using a
partition into cliques. We call the members of a family $\mathcal F$
of disjoint nonempty cliques \emph{bags}. Let $C:=\bigcup_{F\in\mathcal F}F$
and $q:=|\mathcal F|$.

First we show how to multiply $A_C$ by a vector. For distinct bags
$F,F'\in\mathcal F$, we order $v\in F'$ by increasing $d_F(v)$ and
check consecutive inclusions among the sets $N_F(v)$. If two sets
are incomparable, the two corresponding vertices and one vertex of
each difference induce a cycle, as in \cref{lem:compare}. Otherwise
the rows of $A_{F',F}$ are nested. Consequently, ordering the columns
by decreasing column sum puts the ones of each row in a prefix.
Indeed, each column has a suffix of ones in the row order, so the
columns of larger sum contain the supports of all columns of smaller sum.

We store the column order and the prefix length of each row of
$A_{F',F}$. Sorting and scanning all ordered pairs of distinct bags
takes $\soft(n^2)$ time since
$\sum_{F,F'\in\mathcal F}(|F|\cdot|F'|)=|C|^2$.
For a vector indexed by $C$, prefix sums give all contributions from
$A_{F',F}$ in $O(|F|+|F'|)$ time. Within each $F$ we subtract the
diagonal contribution from the sum over $F$. Hence one multiplication
by $A_C$ takes $\soft(nq)$ time.

We also need the weight of $N_C(a)\cap N_C(b)$ on a list of $m$ edges
$ab\in E(V\setminus C)$. For each $F\in\mathcal F$, we precompute
$\wt(N_F(v))$ for every $v\in V$ and apply \cref{lem:compare} to the
$m$ edges. Unless we find a cycle, $N_F(a)\cap N_F(b)$ equals the
smaller of $N_F(a),N_F(b)$ by inclusion. Summing over $F$ gives all
$m$ weights in $\soft(n^2+qm)$ time.

\subsection{Lists of middle vertices}

For nonedges $xz$ with $x$ in a bag $F$, we allow the set of possible
middle vertices to depend on $F$ and $z$. The next lemma bounds the
cost of evaluating the common-neighbor sums by the total list length
and a quadratic preprocessing term.

\begin{lemma}\label{lem:bags}
For each bag $F$ and each $z\notin F$, let $Y_{F,z}\subseteq N(z)\setminus F$
be a given list. For all $x\in F\setminus N(z)$ we can compute
$\wt(Y_{F,z}\cap N(x))$, or find an induced $C_4$, in deterministic
combinatorial time $\soft(n^2+\sum_{F,z}|Y_{F,z}|)$.
\end{lemma}
\begin{proof}
For each $F\in\mathcal F$, we apply \cref{lem:compare} to all
$yz$ with $z\notin F$ and $y\in Y_{F,z}$. We also build the trees
of \cref{sec:paths} for $N_F(v)$ for every $v\notin F$.
Since the bags are disjoint, the total time is
$\soft(n^2+\sum_{F,z}|Y_{F,z}|)$.

Fix $F,z$. For each $y\in Y_{F,z}$, define
$Q_y:=N_F(y)\setminus N_F(z)$. Then for each $x\in F\setminus N(z)$
we have $\wt(Y_{F,z}\cap N(x))=\sum_{y\in Y_{F,z}:\,x\in Q_y}x_y$.
By comparability, $Q_y$ is empty if $d_F(y)\le d_F(z)$, and otherwise
$N_F(y)=N_F(z)\mathbin{\dot\cup}Q_y$. We discard empty $Q_y$ and
group equal $Q_y$ by the root identifier of $N_F(y)$. For each group
we retain a representative $y$ and the sum of the weights in the
group, even if the sum is zero.

We show that the distinct $Q_y$ form a laminar family unless we can
return a cycle. Suppose $Q_y,Q_{y'}$ intersect and neither contains
the other. Let $x\in Q_y\cap Q_{y'}$, $u\in Q_y\setminus Q_{y'}$,
and $v\in Q_{y'}\setminus Q_y$. If $yy'\in E$, then $y,u,v,y'$
induce a cycle because $u,v\in F$. If $yy'\notin E$, then $z,y,x,y'$
induce a cycle because $xz\notin E$ and $y,y'\in N(z)$.

We process the distinct $Q_y$ by increasing size and maintain a
partition of $F$, initially into singletons. For each $Q_y$, let
$\mathcal D_y$ consist of the current parts meeting $Q_y$. Since
$Q_y\subseteq\bigcup_{D\in\mathcal D_y}D$, equality holds precisely
when $\sum_{D\in\mathcal D_y}|D|=|Q_y|$.
On equality we merge $\mathcal D_y$ into $Q_y$ and make $Q_y$ the parent
of the parts in $\mathcal D_y$ in a forest, also for $|Q_y|=1$.
Thus every processed set is contained in one current part.
Otherwise some $D\in\mathcal D_y$ has a member outside $Q_y$.
Since $D$ intersects $Q_y$, $D$ is not a singleton and must be a
previously processed set $Q_{y'}$ of size at most $|Q_y|$. It follows
that $Q_y\setminus D\ne\varnothing$. A scan of $F$ now supplies
$x,u,v$ for the cycle through $y,y'$.

If all merges succeed, the ancestors of the leaf for $x$ are precisely
the distinct sets $Q_y$ containing $x$. We therefore add the group
weights down the forest from parents to children. At the leaf for $x$
we obtain $\wt(Y_{F,z}\cap N(x))$.

It remains to implement the merges without enumerating every $Q_y$.
We construct the tree for $Q_y$ from the tree for $N_F(y)$ when we
reach $Q_y$, caching at each input node the subtraction of $N_F(z)$
on the corresponding interval. On an interval of length $l$, a laminar
family has at most $2l$ distinct restrictions including the empty set.
Indeed, after adding all singletons, the inclusion forest of the nonempty
restrictions has $l$ leaves and at least two children at each internal
node. Restoring the fixed restriction of $N_F(z)$ cannot increase the
number of distinct restrictions. Thus both the input and difference
trees have $O(|F|)$ distinct nodes per depth for all successful merges
combined. A first failed merge adds at most one tree of each kind.

To obtain $\mathcal D_y$, we traverse the tree of $Q_y$, skipping empty
nodes. At each nonempty node visited in a successful merge, we store one
coordinate with bit one. After the merge all one-coordinates of the node
lie in one part and can never separate. Thus at a stored node we need
only look up the current part of the stored coordinate. We expand each
node at most once. With unions by size and sorting to remove duplicate
parts, the time for $F,z$ is $\soft(|F|+|Y_{F,z}|)$. Summing over $F,z$
proves the lemma since $\sum_{F,z}|F|\le n^2$.
\end{proof}

If a fixed set $Y$ of allowed middle vertices also meets $F$, the
contribution from $Y\cap F$ at a nonedge $xz$ with $x\in F$ is
$\wt(Y\cap F\cap N(z))$. Indeed, $x\notin N(z)$ and $x$ sees all of
$F\setminus\{x\}$. Scanning all bags for each $z$ costs $O(n^2)$.
For a list of $m$ ordered pairs $(y,z)$ with $yz\in E$, inserting
$y$ into $Y_{F,z}$ for each eligible $F$ gives total list length at
most $qm$. Thus \cref{lem:bags} takes $\soft(n^2+qm)$ time.

\subsection{The combinatorial evaluation}\label{sec:combinatorial}

We now evaluate $\sq(V)$ using the partition from \cref{lem:peel}
with $r:=\lceil\sqrt n\rceil$. Let $C$ be the union of the removed
bags and $R:=V\setminus C$. The next lemma gives the evaluation
time under the size and codegree guarantees of \cref{lem:peel}.
We impose budgets for all other runs in \cref{sec:finish}.

\begin{lemma}\label{lem:comb}
Suppose $\capn(R)\le r$ and $C$ is partitioned into $q=O(n/r)$ bags.
For any assignment of weights in $\F$, we can evaluate $\sq(V)$ or
find an induced $C_4$ in deterministic combinatorial time $\soft(n^{5/2})$.
\end{lemma}
\begin{proof}
We compute the entries needed in \cref{lem:poly}, repeating the
computation with squared weights wherever $b_{uv}$ occurs.
By symmetry of $A_C$, multiplying each row of $A_C W_C$ and
$A_{R,C}W_C$ by $A_C$ gives $M_C,L$ in $\soft(n^2(1+q))$ time
by \cref{sec:bags}. On $ab\in E(R)$ we obtain $W_{ab}$ by summing
the weights of the smaller neighborhoods in the bags of $C$.
For $Y,Z$ on nonedges $xz$ with $x\in C$, we use
$Y_{F,z}:=N_R(z)$ in \cref{lem:bags} for the bag $F$ containing $x$,
transposing $Y$ when needed. Since there are at most $n^2$ ordered
edges $(y,z)$ with $y\in R$, the total time is $\soft(n^2(1+q))$.

For $M_R$ on nonedges, we list the wedges centered in $R$ by
\cref{lem:list}. Each nonedge of $G$ has at most $\capn(R)\le r$
centers in $R$, so we list at most $n^2r$ wedges. Adding the center
weights at each nonedge $ab\in\overline E(R)$ gives $(M_R)_{ab}$.

For each $a\in R$, define $D_a:=N[a]\cap R$. For $ab\in E(R)$,
$D_a\cap D_b$ consists of $a,b$ and the common neighbors of $a,b$
in $R$. Hence
\[
 (M_R)_{ab}=\wt(D_a\cap D_b)-x_a-x_b
 =\wt(D_a)-\wt(D_a\setminus D_b)-x_a-x_b.
\]
We report $D_a\triangle D_b$ using the trees of \cref{sec:paths}.
Each $z\in D_a\setminus D_b$ gives the wedge $(a,bz)$, and each
$z\in D_b\setminus D_a$ gives $(b,az)$. A wedge can occur at most twice,
once for each choice of the endpoint paired with the center.
Likewise we report $S_a\triangle S_b$ for each $ab\in E(R)$. Each
$u\in S_b\setminus S_a$ gives the wedge $(b,au)$, now uniquely since
$u$ is the only endpoint in $C$. The two directions of the difference
give all $U_{ab},V_{ab}$ in \cref{eq:correction}, using $L$ for $T_{au}$.
Thus the reports take $\soft(n^2r)$ time. By \cref{lem:poly} we obtain
$\sq(V)$ in $\soft(n^2(1+q)+n^2r)=\soft(n^{5/2})$ time.
\end{proof}

\section{Refining the partition}\label{sec:levels}

We refine the partition of \cref{lem:peel} to bound the degrees
between classes of bags of similar sizes. In \cref{lem:comb} we paid
$\soft(n^2q)$ for processing edges in $q$ bags and $\soft(n^2r)$ for
listing wedges when $\capn(R)\le r$. To improve on the choice
$r=\lceil\sqrt n\rceil$, we will use the codegree bound at each phase
$T$ separately.

All finite decimals denote exact rationals. Let $\eta:=10^{-12}$,
$\lambda:=10^{-14}$, $\rho:=10^{-8}$, and $\beta:=10^{-10}$.
A \emph{level} is a multiple of $\lambda$ in $[0,1]$.
Thus the number of levels is independent of $n$.
We first analyze the construction for sufficiently large $n$ conditional
on the guarantees of the randomized subroutines. We account for failures
and the running time on all random choices in \cref{sec:finish}.

We apply \cref{lem:peel} with $r=1$. We assign each bag from phase
$T$ to the least level $h$ with $T\le 2n^h$ and make each remaining
vertex a singleton bag at level zero. For each level $h$, let
$\mathcal F_h$ be the family of bags assigned to $h$ and define
$V_h:=\bigcup_{F\in\mathcal F_h}F$. We maintain the bounds
\begin{equation}\label{eq:level}
 |\mathcal F_h|=O(n^{1-h+\lambda}),\qquad
 \max_{F\in\mathcal F_h}|F|=O(n^h),\qquad
 \capn(V_h)=O(n^h),
\end{equation}
with maximum zero for an empty family.
Indeed, each bag from phase $T$ has size at most $2T\le4n^h$.
If $h>0$, minimality gives $T>2n^{h-\lambda}$, so each such bag
has size at least $T/1024>n^{h-\lambda}/512$. For $h=0$ there are
at most $n$ bags. Finally, the live set at the start of the first
phase assigned to $h$ contains $V_h$ and has nonedge codegree at
most $2T\le4n^h$. In particular, $V_0$ includes the vertices left after the last phase.

\subsection{Extracting large cliques}

We need to control the clique number of $G[V_h]$ even when a clique
meets many bags in $\mathcal F_h$. The next lemma lists all large
maximal cliques in a set of bounded nonedge codegree.

\begin{lemma}\label{lem:catalogue}
Let $U\subseteq V$ satisfy $\capn(U)\le H$ and $|N[v]\cap U|\le D$
for every $v\in U$. Let $r\in\{2,3\}$ and let $b$ be a positive integer
such that $H=o(b)$ and $H^{r-1}D=o(b^r)$. Assume $1\le D\le n$.
In time $\soft(n^2+n^2 D^{r-1}/b^r)$ we can find an induced $C_4$ or
produce a list of cliques in $U$ which, with probability $1-n^{-\omega(1)}$,
contains all maximal cliques of $G[U]$ of size at least $b$.
\end{lemma}
\begin{proof}
If $b>D$, every clique in $U$ has size less than $b$, so we return
the empty list. Otherwise let $m:=\lceil\log_2(n+2)\rceil^2$.
We perform $\lceil mnD^{r-1}/b^r\rceil$ independent trials.

In one trial we draw $u_1$ from $V$ by a padded draw. If $u_1\in U$,
we draw $u_2,\ldots,u_r$ independently from $N[u_1]\cap U$ with
replacement, padding to the least power of two at least $D$.
We skip the trial if $u_1\notin U$ or any draw is null.
Let $I:=U\cap\bigcap_{i=1}^r N[u_i]$. If $I\ne\varnothing$, we make
$m$ padded draws from $I$. For each $v\in U$, let $Z_v$ count the
draws in $N[v]$, treating null draws as misses. We propose the set
$\{v\in U: Z_v\ge m/8\}$.

Let $K$ be a maximal clique in $G[U]$ of size $s\ge b$. For every
$v\in U\setminus K$, maximality gives $w\in K\setminus N(v)$.
Then $N_K(v)\subseteq N(v)\cap N(w)\cap U$, so $d_K(v)\le H$.
Each ordered tuple in $K^r$ has the same probability, at least
$1/(2^rnD^{r-1})$, including tuples with repetitions. Thus with
probability at least $s^r/(2^rnD^{r-1})$ all $u_i$ belong to $K$.
Conditional on $(u_1,\ldots,u_r)\in K^r$, the vertices $u_i$ are
independent uniform members of $K$ and $K\subseteq I$. Hence
\[
 \mathbb E[|I\setminus K|\mid (u_1,\ldots,u_r)\in K^r]
 =\sum_{v\in U\setminus K}\left(\frac{d_K(v)}s\right)^r
 \le \frac{H^{r-1}}{s^r}\sum_{v\in U}d_K(v)
 \le\frac{H^{r-1}D}{s^{r-1}}=o(s).
\]
The last inequality uses $\sum_{v\in U}d_K(v)=\sum_{w\in K}d_U(w)\le sD$.
By Markov's inequality, $|I\setminus K|\le s/100$ with conditional
probability at least $1/2$ for sufficiently large $n$.

Now fix $I\supseteq K$ with $|I\setminus K|\le s/100$.
For $v\in K$ the hit probability $p_v$ of a padded draw from $I$ in
$N[v]$ is at least $s/(2|I|)\ge1/3$. For $v\in U\setminus K$ we have
$p_v\le(H+s/100)/s<1/32$. By independence,
$\mathbb E[2^{Z_v}]=(1+p_v)^m\le e^{mp_v}$ and
$\mathbb E[2^{-Z_v}]=(1-p_v/2)^m\le e^{-mp_v/2}$.
Thus Markov's inequality bounds the probability of excluding $v\in K$
by $2^{m/8}e^{-m/6}$ and of including $v\notin K$ by $2^{-m/8}e^{m/32}$.
Summing over $v$ gives error $e^{-\Omega(m)}$.

Consequently one trial proposes $K$ with probability at least
$cb^r/(nD^{r-1})$ for an absolute constant $c>0$. Since one trial
proposes at most one set, there are at most $nD^{r-1}/(cb^r)$ maximal
cliques of size at least $b$. The probability that any such clique
is missed in all trials is at most
$nD^{r-1}e^{-cm}/(cb^r)=n^{-\omega(1)}$.

After building the neighborhood lists, each trial takes $\soft(n)$
time. We query each proposed set of size at least $b$ in
\cref{lem:matching} and retain exactly the sets with an empty matching,
unless we find a cycle. By maximality, the retained sets are cliques,
and we never discard a clique of size at least $b$. The trials and
queries together cost $\soft(n^2+n^2D^{r-1}/b^r)$ time.
\end{proof}

We use the list from \cref{lem:catalogue} to select disjoint bags.
While a largest listed set $F$ has size at least $b$, we take $F$ as
a bag and remove $F$ from every listed set. We maintain the sizes in
an ordered dictionary and store the incidences at each vertex.
Since each incidence is removed at most once, the time is bounded by
the list construction time up to logarithmic factors.

On the success event of \cref{lem:catalogue}, every clique of size
at least $b$ among the unselected vertices extends to an original
maximal clique on the list. Thus $F$ is a maximum clique at the time
of selection and the unselected vertices finally have clique number
less than $b$. We assign $F$ to the least level $s$ with $|F|\le n^s$.
At the first selection at level $s$, all vertices assigned to $s$ in
the call are still present. Hence their union has clique number at
most $n^s$. We keep selected bags separate until all calls finish.

\subsection{Degree bounds}

We bound degrees between the classes $V_h$ after extracting cliques.
For each $Y\subseteq V$, let $\cl(Y)$ be the clique number of $G[Y]$.
We first relate the degrees into $Y$ to $\cl(Y)$ and $\capn(Y)$.

\begin{lemma}\label{lem:moment}
Let $X,Y\subseteq V$ and $K\ge\max\{8,\cl(Y),\capn(Y)\}$. Then
\begin{equation}\label{eq:moment}
 \sum_{x\in X}d_Y(x)^2\le32n^2\capn(X)+4nK^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $L\subseteq Y$ have size $s>2K$. Any two vertices of degree
greater than $3s/4$ in $G[L]$ have more than $s/2>K$ common neighbors
in $L$, so they are adjacent by $\capn(Y)\le K$. Thus at most
$\cl(Y)\le K<s/2$ vertices have degree greater than $3s/4$.
Each of at least $s/2$ other vertices misses at least
$s/4-1\ge s/8$ vertices of $L$. Counting both orientations gives
$|\overline E(L)|\ge s^2/32$.

For each $x\in X$ with $d_Y(x)>2K$ we apply the bound to $L=N_Y(x)$.
A nonedge $uv\in\overline E(Y)$ belongs to $\overline E(N_Y(x))$
only if $x\in X\cap N(u)\cap N(v)$, which allows at most $\capn(X)$
choices of $x$. Consequently
\begin{align*}
 \sum_{x\in X}d_Y(x)^2
 &\le 4nK^2+32\sum_{x\in X}|\overline E(N_Y(x))|\\
 &\le 4nK^2+32|\overline E(Y)|\capn(X)
 \le 4nK^2+32n^2\capn(X).\qedhere
\end{align*}
\end{proof}

For each level $h$, define $d(h):=(1+h)/2$, $e(h):=.168+.834h$,
and $\kappa(h):=\max\{.4385,e(h)\}$.
First, for each original level $h\le .9999$, we apply
\cref{lem:catalogue} to $V_h$ with $r=2$, $D=n$, and
$b=\lceil n^{d(h)+\eta}\rceil$. Taking $H=4n^h$ in \cref{eq:level}
gives $H=o(b)$ and $HD=O(n^{1+h})=o(b^2)$. Thus the call costs
$\soft(n^2)$ time. Let $U_h$ be the unselected part of $V_h$.
Then $\cl(U_h)<b$.

Next we construct an exceptional set $J$, initially empty.
For each original $h\le .751$, we apply \cref{lem:moment} with
$X=Y=U_h$ and $K=8n^{d(h)+\eta}$. Since $2d(h)=1+h$, we have
$\sum_{x\in U_h}d_{U_h}(x)^2=O(n^{2+h+2\eta})$.
Let $D:=\lceil n^{d(h)+2\eta}\rceil$. Each $v\in U_h$ with
$|N[v]\cap U_h|>D$ contributes at least $D^2$ to the sum.
We therefore move $O(n^{1-2\eta})$ vertices from $U_h$ to $J$
to ensure that every remaining closed degree is at most $D$.

We apply \cref{lem:catalogue} to $U_h\setminus J$ with $r=3$,
$H=4n^h$, closed degree bound $D$, and $b=\lceil n^{\kappa(h)}\rceil$.
Indeed, $\kappa(h)>h$ and
$3\kappa(h)\ge .504+2.502h>2h+d(h)+2\eta$ give $H=o(b)$ and
$H^2D=o(b^3)$. The exponent of $n^2D^2/b^3$ is at most
$3+h+4\eta-3\kappa(h)$. The function $h\mapsto3+h+4\eta-3\kappa(h)$ has slope
$1$ below $(.4385-.168)/.834$ and $1-3\cdot .834<0$ above.
Substitution at the maximum gives an exponent less than $2.02$.

We now update $\mathcal F_h$ and $V_h$ by combining the newly assigned
bags at level $h$ with the nonempty remainders of the original bags
at $h$. In both calls the size threshold exceeds $n^h$ at the original
level $h$, so no selected bag moves to a lower level. Hence each
contributing class satisfies the codegree bound in \cref{eq:level}
at the new level. By minimality of the assigned level $s$, a selected
bag at $s>0$ has size greater than $n^{s-\lambda}$, giving the count
in \cref{eq:level}. Finally, any clique meets the vertices supplied
by one call at level $s$ in a clique of size at most $n^s$.
Since the number of calls is constant, summing over the calls and
including the unselected vertices preserves \cref{eq:level} and gives
\begin{equation}\label{eq:clique}
 \cl(V_h)=
 \begin{cases}
 O(n^{\kappa(h)}) & h\le .751,\\
 O(n^{d(h)+\eta}) & .751<h\le .9999 .
 \end{cases}
\end{equation}

For each pair of levels $g,h\le .751$, define
\begin{equation}\label{eq:k}
 k(g,h):=\max\{d(\min(g,h)),e(\max(g,h))\}.
\end{equation}
Let $i:=\min(g,h)$ and $j:=\max(g,h)$. By \cref{eq:level,eq:clique}
we can take $K=O(n^{\kappa(j)})$ in \cref{lem:moment} with
$X=V_i$ and $Y=V_j$. By Cauchy--Schwarz,
\[
 \left(\sum_{x\in V_i}d_{V_j}(x)\right)^2
 \le n\sum_{x\in V_i}d_{V_j}(x)^2
 =O(n^{3+i}+n^{2+2\kappa(j)})=O(n^{2+2k(g,h)}),
\]
since $.4385<d(0)$ and $2d(i)=1+i$.
We mark every vertex of $V_g$ with more than $\lceil n^{k(g,h)+\eta}\rceil$
neighbors in $V_h$, and conversely, also when $g=h$.
The sum of degrees on each side is $O(n^{1+k(g,h)})$, so at most
$O(n^{1-\eta})$ vertices are marked for $g,h$.

For $g\le .751<h\le .9999$, we use $K=O(n^{d(h)+\eta})$ in
\cref{lem:moment}. Since $d(g)\le d(h)\le .99995$, Cauchy--Schwarz
gives $\sum_{x\in V_g}d_{V_h}(x)=O(n^{1+.99995+\eta})$.
Here we mark only vertices of $V_g$ with more than
$\lceil n^{.99997}\rceil$ neighbors in $V_h$, so at most
$O(n^{1-.00002+\eta})$ vertices are marked.
After scanning all pairs of levels, we move every marked vertex to
$J$ and delete the marked vertices from their bags. Since the number
of levels is constant, $|J|=O(n^{1-\eta})$.

We use the partition
\begin{equation}\label{eq:split}
\begin{gathered}
 R_0:=\bigcup_{h\le .510}V_h,\qquad C:=\bigcup_{.510<h\le .751}V_h,\qquad
 D:=\bigcup_{h>.751}V_h,\qquad S:=\bigcup_{h>.9999}V_h\subseteq D,\\
 R:=R_0\mathbin{\dot\cup}J,\qquad B:=R\mathbin{\dot\cup}C .
\end{gathered}
\end{equation}
Thus $V=B\mathbin{\dot\cup}D$. The numbers of bags in $C,D,S$ are
$O(n^{.490+\lambda})$, $O(n^{.249+\lambda})$, and
$O(n^{.0001+\lambda})$, respectively. By \cref{eq:k} the maximum degrees
in $R_0$ and $B\setminus J$ are $O(n^{.755+\eta})$ and
$O(n^{.8755+\eta})$, respectively. Every vertex of $B\setminus J$
has $O(n^{.99997})$ neighbors in $D\setminus S$.

\section{Products between levels}\label{sec:products}

We will compute the entries of $A_{X,Y}W_Y A_{Y,Z}$ indexed by nonedges,
where $X,Y,Z$ are level classes. The classes may coincide.
A middle vertex with many neighbors in an endpoint bag can be handled
efficiently by \cref{lem:bags}. For the other middle vertices, nesting
within a middle bag will allow us to restrict both outer dimensions of
a matrix product.

\subsection{Rectangular multiplication}

We give the rectangular multiplication bound used for the products
between levels and explain how to implement the bound over $\F$.
For nonnegative rationals $a,b,c$, let $\Om(a,b,c)$ be the infimum
of exponents bounding the exact tensor rank over $\Q$ of matrix
multiplication of dimensions $\lceil n^a\rceil,\lceil n^b\rceil,
\lceil n^c\rceil$. Cyclic symmetry of the trilinear form and
transposition make $\Om$ invariant under permutations.
We use the bound of Uzna\'nski and of Amanov, van den Berg, and
Zuiddam in the following exact rank formulation.

\begin{lemma}[{\cite[Theorem~1.1]{uz}, \cite[Theorem~1.2]{avz}}]\label{lem:rect}
For $a\ge b\ge c\ge0$,
\[
 \Om(a,b,c)\le\psi(a,b,c):=
 \begin{cases}
 a+b & c(a+b)\le ab,\\
 (ab+bc+ca)^2/(4abc) & c(a+b)>ab .
 \end{cases}
\]
\end{lemma}

We extend $\psi$ by permutation. Restriction of the dimensions makes
$\Om$ nondecreasing in each argument. We also need convexity of $\Om$
for rational combinations. Let $z_1,z_2$ be triples of nonnegative
rationals and let $0<p<1$ be rational. For any $\epsilon>0$, we take
identities for $z_1,z_2$ at base sizes $\lceil n^p\rceil$ and
$\lceil n^{1-p}\rceil$ with exponent slack $\epsilon$.
The tensor product multiplies the dimensions and has rank at most
the product of the two ranks. Restricting to the dimensions of
$pz_1+(1-p)z_2$ thus gives an exponent at most
$p\Om(z_1)+(1-p)\Om(z_2)+\epsilon$.
Since $\epsilon$ is arbitrary, $\Om$ is convex for rational combinations.

We next show how a rational upper bound $p$ on $\Om(a,b,c)$ gives a
word RAM algorithm over $\F$ in time $\soft(n^{p+\lambda})$.
Let $(a,b,c)=(a_1,a_2,a_3)/d$ with nonnegative integer numerators
and positive integer denominator. If $a=b=c=0$, direct multiplication
takes constant time. Otherwise we search by increasing encoding length
for an integer $l>0$ and a rational bilinear identity of dimensions
$2^{la_i}$ and rank $r\le2^{ld(p+\lambda/2)}$. We verify each candidate
by comparing trilinear coefficients over $\Q$.
By the definition of $\Om$, at base size $2^{ld}$ the rank is
$O(2^{ld(p+\lambda/4)})$, so sufficiently large $l$ absorbs the
constant. The search takes constant time in $n$ for each of the
finitely many fixed triples and exponent bounds used in the algorithm.

We lift each input entry to an integer in $\{0,1,2\}$. Let $D_0$
be a common denominator for the three linear maps in the identity.
We multiply each map by $D_0$ and recurse on blocks to depth
$s:=\lceil(\log_2 n)/(ld)\rceil$, padding with zeros.
Each level multiplies the scale by $D_0^3$, so the output is
$D_0^{3s}$ times the integer product. We divide by $D_0^{3s}$ exactly
before reducing modulo three. The maximum absolute row sum of the
three fixed integer maps bounds growth at each linear step. Since
each leaf performs one multiplication, all intermediate magnitudes
are at most $C_0^{O(s)}$ for a constant $C_0$, and $O(\log n)$ bits
suffice. Polynomially bounded integer inputs also require $O(\log n)$
bits by the same calculation.

Flattening the multiplication tensor along any one matrix gives a
matrix of rank equal to the number of entries of that matrix.
Thus $r$ dominates each pairwise product of the base dimensions.
Consequently at depth $i$ the linear maps cost $O(r^i r^{s-i})$
arithmetic operations, since each of $r^i$ calls acts on blocks of
at most $r^{s-i}$ entries. As $r^s=O(n^{p+\lambda/2})$, all levels
together take $\soft(n^{p+\lambda})$ word operations.
Increasing the dimension exponents by $\delta_1,\delta_2,\delta_3\ge0$
requires $O(n^{\delta_1+\delta_2+\delta_3})$ products by tiling,
including dimensions of base exponent zero. We compare fixed rational
powers by clearing exponents and using integer arithmetic.

\subsection{Large neighborhoods in endpoint bags}

We first compute contributions to nonedge entries of $A_{X,Y}W_Y A_{Y,Z}$
from middle vertices with many neighbors in an endpoint bag.
Let $X,Y,Z$ be unions of bags in the partition of $V\setminus J$.
For each $v\in V\setminus J$, let $F(v)$ be the bag containing $v$.
If $xz$ is a nonedge, then $F(x)\ne F(z)$.

\begin{lemma}\label{lem:large}
Let $a\ge1$ and suppose $d_X(y)\le D_1$ and $d_Z(y)\le D_2$
for every $y\in Y$. For every nonedge $xz$ with $(x,z)\in X\times Z$,
we can compute the contribution to $(A_{X,Y}W_Y A_{Y,Z})_{xz}$
from common neighbors $y\in Y$ with $y\in F(x)\cup F(z)$ or
$\max\{d_{F(x)}(y),d_{F(z)}(y)\}\ge a$, or return an induced $C_4$,
in time $\soft(n^2+nD_1D_2/a)$.
\end{lemma}
\begin{proof}
For $y\in F(x)\cup F(z)$ we use the scans following \cref{lem:bags}.
Henceforth we exclude both endpoint bags from the middle set.
We precompute $d_F(y)$ for all bags $F$ and all $y\in Y$ in $O(n^2)$
time. For each $y$ there are at most $D_1/a$ bags $F\subseteq X$
with $d_F(y)\ge a$, since the bags are disjoint. For each such $F$
and each $z\in N_Z(y)$ with $z\notin F$ and $y\notin F\cup F(z)$,
we insert $y$ into $Y_{F,z}$ of \cref{lem:bags}.
There are at most $n(D_1/a)D_2$ attempted insertions. Thus
\cref{lem:bags} computes the contribution with $d_{F(x)}(y)\ge a$
in time $\soft(n^2+nD_1D_2/a)$.

Interchanging $X$ and $Z$ gives the contribution with $d_{F(z)}(y)\ge a$
in $\soft(n^2+nD_1D_2/a)$ time. To subtract the intersection, we apply \cref{lem:bags}
once more to $Y_{F,z}$ restricted to vertices $y$ with $d_{F(z)}(y)\ge a$.
The restriction depends only on $y,z$, so one list suffices for all
$x\in F\setminus N(z)$.
\end{proof}

\subsection{The ranges of levels}

We determine when the products between three levels can be evaluated
by restricting the outer dimensions separately in each middle bag.
Let $(X,Y,Z):=(V_g,V_h,V_l)$ for levels $g,h,l\le .751$. We assume
$g\le l$ by transposition. For \cref{eq:split} we will need triples
$(g,h,l)$ satisfying at least one of the conditions
\begin{equation}\label{eq:ranges}
 \max\{g,h,l\}\le .510,\qquad
 \min\{h,l\}\ge .510,\qquad
 h\le .510\le g\le l .
\end{equation}
We call $(g,h,l)$ \emph{critical} if $g,h,l\in[.25-\rho,.25+\rho]$.
We handle critical triples in \cref{sec:critical}.

Let $k:=k(g,h)$, $j:=k(l,h)$, and $\alpha:=k+j-1.25+\beta$.
By the marking step in \cref{sec:levels}, every $y\in Y$ satisfies
$d_X(y)=O(n^{k+\eta})$ and $d_Z(y)=O(n^{j+\eta})$.
If $\alpha\le0$, we enumerate $N_X(y)\times N_Z(y)$ for each $y\in Y$.
The time is $O(n^2+n^{1+k+j+2\eta})=O(n^{2.25-\beta+2\eta})$.
If $\alpha>0$, we apply \cref{lem:large} with $a:=\lceil n^\alpha\rceil$.
The time is $\soft(n^2+n^{1+k+j+2\eta-\alpha})=\soft(n^{2.25-\beta+2\eta})$.

Suppose $\alpha>0$. For each $v\in X\cup Z$ and $y\in Y$, define
\begin{equation}\label{eq:mask}
 P_{vy}:=
 \begin{cases}
 1 & vy\in E,\ F(v)\ne F(y),\ d_{F(v)}(y)<a,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
After \cref{lem:large}, the contribution still needed at a nonedge
$xz$ is $\sum_{y\in Y}(P_{xy}\cdot x_y\cdot P_{zy})$.
We compute the sum separately for each middle bag $F\subseteq Y$.
We call a row $v$ \emph{active} for $F$ if $P_{vy}=1$ for some $y\in F$.
For any endpoint bag $F'\ne F$, the sets $N_{F'}(y)$ for $y\in F$
are nested by the test in \cref{sec:bags}. The union of the sets
of size less than $a$ has size less than $a$, since the union equals
the largest such set when nonempty. Hence fewer than $a$ rows in
$F'$ are active, and no row in $F$ is active for $F$.
By \cref{eq:level} at most $O(n^{u+\lambda})$ rows in $X$ and
$O(n^{v+\lambda})$ in $Z$ are active, where
\begin{equation}\label{eq:uv}
 u:=\min(1,1-g+\alpha),\qquad v:=\min(1,1-l+\alpha).
\end{equation}

We form the lists of active rows by scanning the incidences of $P$ once.
For each $F$ we initialize and multiply only the restrictions to active
rows, and add the products at nonedges. The number of entries read
or written for $F$ is bounded by the sum of the pairwise products of
the three dimensions. By \cref{eq:level} there are $O(n^{1-h+\lambda})$
bags $F$, each of size $O(n^h)$. Thus a rational upper bound $w$ on
$1-h+\Om(u,h,v)$ gives time $\soft(n^2+n^{w+4\lambda})$. The four
copies of $\lambda$ account for the bag count, tiling each of the
two outer dimensions, and implementing the rank bound.

The next lemma supplies the exponent bound for every noncritical
triple needed in \cref{eq:ranges}.
\begin{lemma}\label{lem:shapes}
If $(g,h,l)$ is noncritical, satisfies at least one condition in
\cref{eq:ranges}, and has $\alpha\ge0$, then
$1-h+\Om(u,h,v)\le 2.249999999$.
\end{lemma}
\begin{proof}
We use monotonicity and convexity of $\Om$ to reduce the estimate
to the endpoints in \cref{tab:shapes}. For each row, let $w$ be the
entry in the last column and let $a\ge b\ge c$ be the decreasing
rearrangement of $u',h,v'$ at either endpoint. Substitution gives
$a+b<w-1+h$ when $c(a+b)\le ab$, and
$(ab+bc+ca)^2<4abc(w-1+h)$ when $c(a+b)>ab$.
Thus \cref{lem:rect} gives $1-h+\Om(u',h,v')<w$ at both endpoints.
Since $u',v'$ are affine in $h$ in each row, convexity extends the
bound to the whole interval.

\begin{table}[htbp]
\centering
\caption{Upper bounds on $1-h+\Om(u',h,v')$ for the indicated intervals of $h$.}
\label{tab:shapes}
\begin{tabular}{@{}ccccc@{}}
\toprule
 & Range of $h$ & $u'$ & $v'$ & Bound\\
\midrule
1 & $[.30,.751]$ & $.7501$ & $.7501$ & $2.21$\\
2 & $[.30,.751]$ & $1$ & $.5001$ & $2.21$\\
3 & $[.436,.510]$ & $1$ & $2e(h)-.5+.0001$ & $2.21$\\
4 & $[.510,.751]$ & $1$ & $e(h)-.005+.0001$ & $2.18$\\
5 & $[.510,.751]$ & $1$ & $2e(h)-.760+.0001$ & $2.21$\\
6 & $[0,.510]$ & $.2401+h$ & $.2401+h$ & $2.04$\\
7 & $[0,.510]$ & $.5344+h/2$ & $.3334+h/2$ & $1.94$\\
8 & $[0,.510]$ & $.628$ & $.588$ & $2.22$\\
\bottomrule
\end{tabular}
\end{table}

Let $p:=\min(g,h)$ and $q:=\min(l,h)$. Since $g\le l$, we have
$p\le q$ and $k\le j$ by \cref{eq:k}.
First suppose $k=d(p)$ and $j=d(q)$. Then
$\alpha=(p+q)/2-.25+\beta\ge0$, so $p+q\ge .5-2\beta$.
Let $s:=(q-p)/2$. Substituting in \cref{eq:uv} gives
\[
 u\le\min\{1,.75+\beta+s\},\qquad
 v\le .75+\beta-s-(l-q).
\]
For $h\ge .30$ and $0\le s\le .25-\beta$, the pair
$(.75+\beta+s,.75+\beta-s)$ varies linearly from
$(.75+\beta,.75+\beta)$ to $(1,.5+2\beta)$.
Both endpoints are bounded coordinatewise by the pairs in rows 1
and 2 of \cref{tab:shapes}, respectively. Thus convexity gives
$1-h+\Om(u,h,v)<2.21$. For $s>.25-\beta$, we have $u\le1$ and
$v\le .5+2\beta$, so row 2 of \cref{tab:shapes} suffices.

For $h\le .30$, define $u':=.75+\beta+s$ and
$v':=.75+\beta-s-\min\{.01,l-q\}$. Since
$2s=2q-(p+q)\le2h-.5+2\beta$, we have $u',v'\ge .69$.
Consequently $u'v'/(u'+v')\ge .69/2>h$. By \cref{lem:rect},
\[
 1-h+\Om(u,h,v)\le1-h+u'+v'
 =2.5+2\beta-h-\min\{.01,l-q\}.
\]
We have $h\ge(p+q)/2\ge .25-\beta$. If $g<.25-\rho$, then
$h\ge q\ge .5-2\beta-p>.25+\rho-2\beta$.
Otherwise noncriticality forces $\max\{h,l\}>.25+\rho$.
Since $q=\min(l,h)$, we have $h+l-q=\max\{h,l\}$, and
$h+.01\ge .25+\rho$. In either event,
$h+\min\{.01,l-q\}\ge .25+\rho-2\beta$.
Thus $1-h+\Om(u,h,v)\le2.25-\rho+4\beta=2.2499999904$.

We may now assume $k>d(p)$ or $j>d(q)$.
If $j=d(q)$, then $k>d(p)$ forces $g<h$, since $g\ge h$ would
give $p=q=h$ and $d(p)\le k\le j=d(q)$. Hence $k=e(h)$ and
\begin{equation}\label{eq:one-max}
 v\le 1-l+e(h)+d(q)-1.25+\beta
 \le .25+e(h)-q/2+\beta .
\end{equation}

Suppose $\max\{g,h,l\}\le .510$. Since $k\le j$ and $\alpha\ge0$,
we have $j\ge .625-\beta>e(.510)$, so $j=d(q)$.
Then $e(h)+d(q)\ge1.25-\beta$ implies
$h\ge q\ge1.5-2e(h)-2\beta$, whence $h>.436$.
By \cref{eq:one-max}, $v\le2e(h)-.5+2\beta$.
Thus $u\le1$ and row 3 of \cref{tab:shapes} gives the bound.

Suppose $\min\{h,l\}\ge .510$. If $j=d(q)$, \cref{eq:one-max}
gives $v\le e(h)-.005+\beta$ since $q\ge .510$.
If $j=e(l)$ and $l\ge h$, then $k\le j$ gives
$v\le2j-l-.25+\beta=.086+.668l+\beta\le .587668+\beta$.
Both estimates allow row 4 of \cref{tab:shapes}, since
$e(.510)-.005=.58834$. If $j=e(h)$ and $h\ge l$, then
$v\le2e(h)-l-.25+\beta\le2e(h)-.760+\beta$, as required for row 5
of \cref{tab:shapes}.

Finally suppose $h\le .510\le g\le l$. Then $k=\max\{d(h),e(g)\}$
and $j=\max\{d(h),e(l)\}$. The case $j=d(h)$ already has
$k=j=d(h)$, and directly gives $u,v\le .24+h+\beta$ as in row 6
of \cref{tab:shapes}. If $k=d(h)$ and $j=e(l)$, then
\begin{align*}
 u&\le .418+h/2+.834l-g+\beta\le .534334+h/2+\beta,\\
 v&\le .418+h/2-.166l+\beta\le .33334+h/2+\beta .
\end{align*}
If $k=e(g)$ and $j=e(l)$, we instead obtain
\begin{align*}
 u&\le .086-.166g+.834l+\beta<.628,\\
 v&\le .086+.834g-.166l+\beta<.588 .
\end{align*}
Here we used $.510\le g\le l\le .751$. Rows 7 and 8 of
\cref{tab:shapes} apply to $k=d(h),j=e(l)$ and $k=e(g),j=e(l)$,
respectively, completing the proof.
\end{proof}

\section{Levels close to one fourth}\label{sec:critical}

We compute the nonedge entries for critical triples $(g,h,l)$.
At $g=h=l=1/4$, \cref{eq:uv} gives $u=v=.75+\beta$.
The cost exponent $1-h+u+v=2.25+2\beta$ for writing all active
blocks already exceeds $9/4$. We will delete entries from the factors,
add the contributions of the deleted entries separately, and recover
the nonzero positions of the unweighted products that remain.

Let $U:=\bigcup_{|h-.25|\le\rho}V_h$. In this section all neighborhoods
are restricted to $U$. Let $\Delta,H,K,t$ be the maximum degree in
$G[U]$, the maximum of $\capn(U)$ and the largest bag size in $U$,
the clique number $\cl(U)$, and the number of bags in $U$, respectively,
each increased to one if zero. By \cref{eq:level,eq:clique,eq:k}
and the marking step in \cref{sec:levels}, we have
\[
 \Delta=O(n^{.6250001}),\quad H=O(n^{.2500001}),\quad
 K=O(n^{.439}),\quad t=O(n^{.75001}).
\]
For a critical triple $(g,h,l)$, setting $x_y=0$ for $y\in U\setminus V_h$
reduces the desired computation to evaluating $A_U W_U A_U$ on nonedges
and restricting to $V_g\times V_l$.

\subsection{Second moments of codegrees}

For each pair of distinct vertices $y,z\in U$, define
$\nu_{yz}:=|N(y)\cap N(z)|$. Although $\nu_{yz}\le H$ for nonedges
$yz$, we also need to control pairs with $\nu_{yz}>H$.
The next lemma bounds the sum of $\nu_{yz}^2$ in the ranges used
to analyze the deletions.

\begin{lemma}\label{lem:tails}
For unordered pairs of distinct vertices $y,z\in U$, we have
\begin{align*}
 \sum_{yz\in E(U)} \nu_{yz}^2&=O(n^{2.51501}),\\
 \sum_{n^{.445}<\nu_{yz}<n^{.610}}\nu_{yz}^2&=O(n^{2.4961}),&
 \sum_{\nu_{yz}\ge n^{.610}}\nu_{yz}^2&=O(n^{2.5001}).
\end{align*}
\end{lemma}
\begin{proof}
We first derive two consequences of $\capn(U)\le H$.
Let $L\subseteq U$ have $b$ nonedges and let $k$ be the size of a
maximal matching in $\overline E(L)$. For each matched nonedge $uv$,
at most $H$ of the $2(k-1)$ other endpoints see both $u$ and $v$.
Every other endpoint accounts for a missing cross pair incident to
$u$ or $v$. As each cross pair is counted at most twice,
$k(2(k-1)-H)\le2b$. Hence removing the $2k=O(H+\sqrt b)$ matched
endpoints leaves a clique by maximality.

Next let $F\subseteq U$ be a clique with $|F|>H$. If $v\in U\setminus F$
has $d_F(v)>H$, then $v$ sees all of $F$. Otherwise a missed member
$w\in F$ would give $\nu_{vw}\ge d_F(v)>H$. Any two such vertices
share all of $F$ as common neighbors and hence are adjacent.
Consequently $F\cup\{v\in U\setminus F:d_F(v)>H\}$ is a clique of
size at most $K$.

Fix $y\in U$ and $q\ge n^{.445}$. Let $X:=N(y)$, and for each
$z\in U\setminus\{y\}$ define $X_z:=X\cap N(z)$.
Let $Z:=\{z\in U\setminus\{y\}:q\le|X_z|\le2q\}$ and $m:=|Z|$.
We bound $mq^2$, which controls the contribution of $Z$ for $y$.
We may assume $m>0$, so $q\le\Delta$.

For each $z\in Z$, let $B_z$ be the endpoints of a maximal matching
of nonedges in $N(z)\cap Z$, and let $R_z:=(N(z)\cap Z)\setminus B_z$.
Then $R_z$ is a clique. Let $b_z:=|\overline E(N(z)\cap Z)|$.
Since a nonedge in $Z$ has at most $H$ common neighbors,
$\sum_{z\in Z}b_z\le Hm^2$. The bound on matching size and
Cauchy--Schwarz give
\begin{equation}\label{eq:badrows}
 \sum_{z\in Z}|B_z|
 =O\left(mH+\sqrt{m\sum_{z\in Z}b_z}\right)
 =O(mH+m\sqrt{Hm}).
\end{equation}
If $|R_z|\le H$, let $X'_z:=X_z$. Otherwise we obtain $X'_z$ by
deleting from $X_z$ all members of $R_z$ and all vertices with
more than $H$ neighbors in $R_z$. By the clique extension argument
for $F=R_z$, we delete at most $K=o(q)$ vertices. Thus
$|X'_z|\ge q/2$ and $d_{R_z}(x)\le H$ for each $x\in X'_z$.

We next bound the number of large intersections with one fixed $X_z$.
Let $\gamma:=.002$. For each $z\in Z$, define
$L_z:=\{z'\in Z\setminus\{z\}:|X_z\cap X_{z'}|\ge qn^{-\gamma}\}$.
We claim that
\begin{equation}\label{eq:close}
 |L_z|=O(Hn^{3\gamma}).
\end{equation}
Suppose to the contrary that $l:=|L_z|>Hn^{3\gamma}$.
Double counting gives
$\sum_{x\in X_z}|L_z\cap N(x)|=\sum_{z'\in L_z}|X_z\cap X_{z'}|
\ge lqn^{-\gamma}$.
For each $x\in X_z$, we remove the endpoints of a maximal matching
of nonedges in $L_z\cap N(x)$. The sum of the numbers of nonedges
over $x\in X_z$ is at most $Hl^2$. Thus by Cauchy--Schwarz and
$|X_z|\le2q$, we remove $O(qH+l\sqrt{Hq})$ endpoints in total.
Dividing by $lqn^{-\gamma}$ gives
$O(Hn^\gamma/l+n^\gamma\sqrt{H/q})=o(1)$.
Hence for some $x\in X_z$ the clique $F$ left in $L_z\cap N(x)$
has size $\Omega(ln^{-\gamma})$.

Each $z'\in F$ sees at least $qn^{-\gamma}$ members of $X_z$.
Since $|F|=\Omega(ln^{-\gamma})>H$, at most $K$ vertices of $X_z$
see more than $H$ members of $F$. Counting incidences in both
directions yields
\[
 |F|qn^{-\gamma}\le\sum_{z'\in F}d_{X_z}(z')
 =\sum_{x\in X_z}d_F(x)\le2qH+K|F|.
\]
But $K=o(qn^{-\gamma})$ and $Hn^\gamma=o(|F|)$, so dividing by
$|F|qn^{-\gamma}$ gives a contradiction. This proves \cref{eq:close}.

For each $x\in X$, define $c_x:=|\{z\in Z:x\in X'_z\}|$.
By Cauchy--Schwarz and $|X|\le\Delta$,
\[
 \frac{m^2q^2}{4\Delta}
 \le\frac{(\sum_{z\in Z}|X'_z|)^2}{|X|}
 =\frac{(\sum_{x\in X}c_x)^2}{|X|}
 \le\sum_{x\in X}c_x^2
 =\sum_{z,z'\in Z}|X'_z\cap X'_{z'}|.
\]
The diagonal $z=z'$ contributes at most $2mq$, and nonedges $zz'$
contribute at most $Hm^2$. For fixed $z$, the contribution from
$z'\in R_z$ is at most $\sum_{x\in X'_z}d_{R_z}(x)\le2qH$.
For $z'\in B_z\cap L_z$ we use $|X'_z\cap X'_{z'}|\le2q$.
For $z'\in B_z\setminus L_z$ we use $|X'_z\cap X'_{z'}|<qn^{-\gamma}$.
Thus \cref{eq:badrows,eq:close} give
\[
 \frac{m^2q^2}{4\Delta}
 \le O\bigl(Hm^2+mqHn^{3\gamma}+qn^{-\gamma}m\sqrt{Hm}\bigr).
\]
Since $H\Delta=o(q^2)$, we can absorb $O(Hm^2)$ into $m^2q^2/(4\Delta)$.
If $mqHn^{3\gamma}\ge qn^{-\gamma}m\sqrt{Hm}$, division by $m$
gives $mq^2=O(\Delta Hqn^{3\gamma})$.
Otherwise division by $m^{3/2}$ gives
$\sqrt m\,q=O(\Delta\sqrt Hn^{-\gamma})$.
Squaring and combining the alternatives yields
$mq^2=O(\Delta Hqn^{3\gamma}+\Delta^2Hn^{-2\gamma})$.

For $q\le n^{.610}$, substitution gives
$mq^2=O(n^{1.4910002}+n^{1.4960003})=O(n^{1.4960003})$.
For $q\ge n^{.610}$ we instead bound every intersection with
$z'\in B_z$ by $2q$. By \cref{eq:badrows} the contribution is at
most $O(qmH+qm\sqrt{Hm})$, giving
$mq^2=O(\Delta Hq+\Delta^2H)=O(n^{1.5000003})$ since $q\le\Delta$.
We sum over $y$ and dyadic intervals of codegrees starting at
$n^{.445}$ and $n^{.610}$ for the two ranges. In each interval
$\nu_{yz}^2\le4q^2$, so the two sums are
$O(n^{2.4960003}\log n)$ and $O(n^{2.5000003}\log n)$, respectively.
Finally, the edges with $\nu_{yz}\le n^{.445}$ contribute at most
$n\Delta n^{.890}=O(n^{2.5150001})$. Adding the three contributions
proves the bound for $E(U)$.
\end{proof}

\subsection{Restricting the factors}

We restrict the factors of $A_U W_U A_U$ so that each surviving
entry satisfies degree bounds in both endpoint bags.
We first apply \cref{lem:large} with $X=Y=Z=U$ and
$a:=\lceil n^{.0001}\rceil$ in time
$\soft(n^2+n\Delta^2/a)=\soft(n^{2.2499002})$.
Let $P$ initially be the matrix in \cref{eq:mask} for $U$ and $a$.
We must compute $PW_U P^{\mathsf T}$ on nonedges.

We first extend the bound on active rows in \cref{sec:products}
from a bag to any clique $C'\subseteq U$ of columns.
For each row bag $F$ we check nesting of the sets $N_F(y)$ for
$y\in C'\setminus F$ by sorting by size and scanning consecutive pairs.
As in \cref{sec:bags}, failure gives an induced cycle. The checks take
$\soft(n|C'|)$ time. By nesting, the union of the sets $N_F(y)$ of
size less than $a$ has size less than $a$. Since columns in $C'\cap F$
vanish on $F$ by \cref{eq:mask}, at most $a$ rows of $F$ are active
for $C'$. Summing over the $t$ bags gives a bound of
\begin{equation}\label{eq:active}
 s:=ta=O(n^{.75011})
\end{equation}
active rows, which remains valid after any deletions of ones from $P$.

Whenever we delete ones in a block of columns, let $M,N$ be the blocks
before and after deletion, respectively. Define $D':=M-N$ and let
$W'$ be the restriction of $W_U$ to the block. We accumulate the change
at each requested entry using
\begin{equation}\label{eq:loss}
 MW'M^{\mathsf T}-NW'N^{\mathsf T}
 =D'W'M^{\mathsf T}+NW'(D')^{\mathsf T}.
\end{equation}
Indeed, the terms with a deleted left entry occur in $D'W'M^{\mathsf T}$,
and those with a surviving left entry and a deleted right entry occur
in $NW'(D')^{\mathsf T}$. Summing \cref{eq:loss} over successive
deletions recovers the difference between the initial and final products.

Let $b_0:=\lceil n^{.1245}\rceil$. For each column bag $F$ we first
delete the ones in rows $x$ with $d_F(x)<b_0$. By \cref{eq:active}
we delete at most $sb_0$ ones per bag. For each deletion we scan the
at most $\Delta$ incident rows in the column to evaluate \cref{eq:loss},
using the two disjoint conditions on the left entry. Thus the time
is $O(tsb_0\Delta)=O(n^{2.2496201})$.

Next, in each $F$ we delete the ones in rows $x$ with $d_F(x)>n^{.1255}$.
Since $\sum_{x\in U}d_F(x)\le |F|\Delta$, at most
$H\Delta/n^{.1255}=O(n^{.7495002})$ rows change per bag.
In each product of \cref{eq:loss}, only one outer dimension needs
all $s$ rows. The other is at most $O(n^{.7495002})$, and the middle
dimension is at most $H$. By \cref{lem:rect}, the time exponent over
all bags before multiplication slack is at most
$.75001+.7495002+.75011=2.2496202$.
Consequently every remaining one $P_{xy}$ satisfies
\begin{equation}\label{eq:window}
 b_0\le d_{F(y)}(x)\le n^{.1255},\qquad d_{F(x)}(y)<a .
\end{equation}
All degrees in \cref{eq:window} refer to $G[U]$, even after further
deletions from $P$.

\subsection{Deleting entries using a sampled nonedge}

We next reduce the number of positions needed in the products for
individual bags. For each $x,c\in U$, let $\mathcal F_{xc}$ be the
family of column bags $F$ containing some $y$ with $P_{xy}=P_{cy}=1$.
Define $Z(P):=\sum_{x,c\in U:\,x\le c}|\mathcal F_{xc}|$.
Thus $Z(P)$ counts the support of the unweighted integer products
separately for each bag, counting unordered row pairs and including
the diagonal. We will reduce $Z(P)$ to at most $n^{2.2495}$.

In each trial we make two independent padded draws from $V$. Unless
we obtain a nonedge $xc$ in $U$, the trial fails. Otherwise we scan
$N(x)\cap N(c)$, which has size at most $H$. If two members $y,z$
are nonadjacent, we return $x,y,c,z$. Let $g_*:=\lceil n^{.01}\rceil$.
For each $F\in\mathcal F_{xc}$ with $|F\cap N(x)\cap N(c)|\le g_*$,
we select the least $y\in F$ with $P_{xy}=P_{cy}=1$.
Let $C'_{xc}$ consist of the selected vertices. For a fixed trial
we abbreviate $C'_{xc}$ to $C'$. By \cref{eq:mask}, no bag meeting
$C'$ contains $x$ or $c$.

For every bag $F$ meeting $C'$, we compare $N_F(z)$ with $N_F(x)$
and $N_F(c)$ for every $z\in C'\setminus F$, and compare all pairs
of sets $N_F(z),N_F(w)$ for $z,w\in C'\setminus F$.
Since $C'$ is a clique of common neighbors of $x,c$, each comparison
concerns an edge. Thus a failed inclusion test in both directions
gives a cycle by \cref{sec:paths}. There are at most $H$ bags, at most
$O(H^2)$ comparisons per bag, and at most $H$ coordinates per comparison.
Including the initial scan, the cost is $O(n+H^4)$.

For each $v\in U$, define $r_v:=\sum_{y\in C'}P_{vy}$. We compute
all $r_v$ from the column lists in $O(n+H\Delta)$ time.
A trial succeeds if we return a cycle or if
\begin{equation}\label{eq:heavy}
 \sum_{v:\,r_v\ge n^{.22}}r_v\ge n^{.845}.
\end{equation}
When \cref{eq:heavy} holds, we check nesting for $C'$ as in
\cref{eq:active} and delete all ones $P_{vy}$ with $y\in C'$ and
$r_v\ge n^{.22}$.

Since $\sum_v r_v\le H\Delta$, at most
$H\Delta/n^{.22}=O(n^{.6550002})$ rows change. By \cref{eq:active,eq:loss}
and \cref{lem:rect}, the exponent per deletion step before slack is
at most $.6550002+.75011=1.4051102$, with middle exponent $.2500001$.
Using flags for $P$ and static adjacency lists, we gather and update
the columns in $O(n|C'|)$ time besides writing the active blocks and
accumulating their products. Since $P$ initially has at most $n\Delta$
ones, \cref{eq:heavy} allows at most $n\Delta/n^{.845}=O(n^{.7800001})$
deletion steps.

In each round we perform up to $\lceil n^{.002}\rceil$ independent
trials, stopping at the first success. We start a new round after each
deletion step and stop after the first round without a success.
Including the final round, the time is
$\soft(n^{.7800001}(n^{.002}(n+H^4+H\Delta)+n^{1.4051102+\lambda}))
=\soft(n^{2.19})$.

The next lemma bounds the number of nonedges $xc$ that produce a
cycle or satisfy \cref{eq:heavy} while $Z(P)$ exceeds the target.
\begin{lemma}\label{lem:success}
For any fixed current matrix $P$ with $Z(P)>n^{2.2495}$,
at least $\Omega(n^{1.9987998})$ nonedges give a successful trial.
\end{lemma}
\begin{proof}
We first identify the nonedges that account for most of $Z(P)$.
The diagonal contributes at most $nt$. Since each bag in $\mathcal F_{xc}$
contains a common neighbor of $x,c$, Cauchy--Schwarz and \cref{lem:tails}
give
\[
 \sum_{xc\in E(U)}|\mathcal F_{xc}|\le\sum_{xc\in E(U)}\nu_{xc}
 \le\Bigl(|E(U)|\sum_{xc\in E(U)}\nu_{xc}^2\Bigr)^{1/2}
 =O((n\Delta n^{2.51501})^{1/2})=O(n^{2.071}).
\]
Let $\mathcal N:=\{xc\in\overline E(U):|\mathcal F_{xc}|\ge n^{.2493}\}$.
The nonedges outside $\mathcal N$ contribute at most $n^{2.2493}$.
For each $xc\in\mathcal N$, let $k_{xc}:=|C'_{xc}|$, defining $C'_{xc}$
even if a check would return a cycle. At most $H/g_*=o(n^{.2493})$
bags in $\mathcal F_{xc}$ are skipped, so $k_{xc}\ge|\mathcal F_{xc}|/2$.
Using $Z(P)>n^{2.2495}$ and then multiplying by the minimum $k_{xc}$,
we obtain
\begin{equation}\label{eq:mass}
 \tfrac12 n^{.2493}\le k_{xc}\le H,\qquad
 \sum_{xc\in\mathcal N}k_{xc}=\Omega(n^{2.2495}),\qquad
 \sum_{xc\in\mathcal N}k_{xc}^2=\Omega(n^{2.4988}).
\end{equation}

We show that unsuccessful $xc\in\mathcal N$ contribute
$o(n^{2.4988})$ to $\sum_{xc\in\mathcal N}k_{xc}^2$.
For a nonedge $xc$ passing the clique and comparability checks, we
count one \emph{occurrence} $(xc,yz)$ for each unordered pair of distinct
$y,z\in C'_{xc}$. For distinct $y,z\in U$, define
$\tau_{yz}:=\sum_{v\in U}(P_{vy}\cdot P_{vz})\le\nu_{yz}$.
Both $x$ and $c$ lie among the $\tau_{yz}$ common rows. Thus a fixed
$yz$ occurs for at most $\tau_{yz}^2$ nonedges.
We call $yz$ \emph{high} if $\tau_{yz}\ge n^{.605}$.

We define three types of exceptional occurrences $(xc,yz)$ and bound
the number of each type over all $xc\in\mathcal N$ passing the checks.

First, suppose $\tau_{yz}<n^{.605}$ and $\nu_{yz}>n^{.445}$.
For $\nu_{yz}<n^{.610}$, we bound $\tau_{yz}^2$ by $\nu_{yz}^2$.
For $\nu_{yz}\ge n^{.610}$, we have
$\tau_{yz}^2\le n^{1.210}\le n^{-.010}\nu_{yz}^2$.
Hence \cref{lem:tails} bounds the number of such occurrences by
$O(n^{2.4961}+n^{-.010}n^{2.5001})$.

Second, suppose $\nu_{yz}\le n^{.445}$ and
$\max\{d_{F(y)}(z),d_{F(z)}(y)\}\le g_*$.
For two fixed bags the neighborhoods of size at most $g_*$ in either
direction have union of size at most $g_*$ by nesting in \cref{sec:bags}.
Since $yz\in E$, each endpoint must belong to the corresponding union.
Thus at most $t^2g_*^2$ pairs $yz$ qualify, for a total of at most
$t^2g_*^2n^{.890}=O(n^{2.41002})$ occurrences.

Third, suppose $g_*<d_F(z)<n^{.22}$ for $F:=F(y)$, allowing $y,z$
to be interchanged. By \cref{eq:window}, the sets $N_F(x),N_F(c)$
have size at least $b_0$, and the choice of $F$ gives
$|N_F(x)\cap N_F(c)|\le g_*<b_0$. Thus neither contains the other.
The comparisons with $z$ show that $N_F(z)$ is comparable with
$N_F(x)$ and $N_F(c)$. Since $|N_F(z)|>g_*$, we cannot have
$N_F(z)\subseteq N_F(x)\cap N_F(c)$. Hence
$N_F(x)\cup N_F(c)\subseteq N_F(z)$.

For each such $F,z$, define
$X_{F,z}:=\{v\in N(z)\setminus F:N_F(v)\subseteq N_F(z),\
d_F(v)\ge b_0\}$. Then $x,c\in X_{F,z}$. Since $xc$ selects at
most one representative in $F$, there are at most $|X_{F,z}|^2$
occurrences for $F,z$. Counting incidences gives
\[
 b_0|X_{F,z}|\le\sum_{v\in X_{F,z}}d_F(v)
 =\sum_{y'\in N_F(z)}|N(y')\cap X_{F,z}|
 \le\sum_{y'\in N_F(z)}\nu_{y'z}.
\]
By Cauchy--Schwarz,
$|X_{F,z}|^2\le n^{.22}b_0^{-2}\sum_{y'\in N_F(z)}\nu_{y'z}^2$.
Each ordered edge $(y',z)$ determines $F=F(y')$. Hence summing over
$F,z$ and using \cref{lem:tails} gives at most
$O(n^{.22-.249}\sum_{y'z\in E(U)}\nu_{y'z}^2)=O(n^{2.48601})$
occurrences. The total number of exceptional occurrences of all three
types is therefore $o(n^{2.4988})$.

We now fix $xc\in\mathcal N$ passing the checks. Let $C':=C'_{xc}$
and $k':=k_{xc}$. We show that $\Omega((k')^2)$ occurrences for $xc$
are exceptional or have a high pair. On $C'$ we draw an arc $z\to y$
for distinct $z,y$ if $d_{F(y)}(z)\ge n^{.22}$.
If there are fewer than $(k')^2/4$ arcs, at least
$\binom{k'}2-(k')^2/4=\Omega((k')^2)$ pairs have no arc in either
direction. For a non-high pair $yz$ among them, $\nu_{yz}>n^{.445}$
gives the first type of exception. Otherwise either both degrees into
the opposite bags are at most $g_*$ or one lies in $(g_*,n^{.22})$,
giving the second or third type.

Suppose there are at least $(k')^2/4$ arcs. For each $y\in C'$, let
$l_y$ be the indegree of $y$. By Cauchy--Schwarz,
\[
 \sum_{y\in C'}\binom{l_y}{2}
 =\tfrac12\Bigl(\sum_{y\in C'}l_y^2-\sum_{y\in C'}l_y\Bigr)
 \ge\tfrac12\bigl((k')^3/16-(k')^2\bigr).
\]
The sum counts common outneighbors of unordered pairs $zw$.
Each pair has at most $k'$ common outneighbors, and pairs with fewer
than $k'/64$ contribute at most $(k')^3/128$ in total. Hence
$\Omega((k')^2)$ pairs $zw$ have at least $k'/64$ common outneighbors.
For each common outneighbor $y$, the checks in $F(y)$ certify that
$N_{F(y)}(z),N_{F(y)}(w)$ are nested, and both have size at least
$n^{.22}$. Distinct representatives $y$ have disjoint bags.
Consequently $\nu_{zw}\ge k'n^{.22}/64>n^{.46}$ for large $n$
by \cref{eq:mass}. Thus $zw$ is high or $(xc,zw)$ is exceptional
by the condition $\nu_{zw}>n^{.445}$.

In either case, if $\Omega((k')^2)$ pairs are high, expanding the
squares of $r_v$ gives
\[
 \sum_{v\in U}r_v^2
 \ge 2\sum_{\substack{y,z\in C'\\y<z}}\tau_{yz}
 =\Omega((k')^2n^{.605})=\Omega(n^{1.1036}).
\]
The rows with $r_v<n^{.22}$ contribute at most
$n^{.22}\sum_{v\in U}r_v\le n^{.22}H\Delta=O(n^{1.0950002})$.
Since $r_v^2\le Hr_v$, we obtain
$\sum_{v:\,r_v\ge n^{.22}}r_v=\Omega(n^{1.1036}/H)
=\Omega(n^{.8535999})$, which implies \cref{eq:heavy}.

Thus for each unsuccessful $xc\in\mathcal N$ at least a fixed positive
fraction of $k_{xc}^2$ occurrences must be exceptional.
Their total is $o(n^{2.4988})$, so by \cref{eq:mass} the successful
nonedges contribute $\Omega(n^{2.4988})$ to
$\sum_{xc\in\mathcal N}k_{xc}^2$. Each $k_{xc}^2$ is at most $H^2$,
giving $\Omega(n^{2.4988}/H^2)=\Omega(n^{1.9987998})$ successful nonedges.
\end{proof}

Conditional on any history with $Z(P)>n^{2.2495}$, each ordered pair
has probability at least $1/(4n^2)$ in a fresh trial.
By \cref{lem:success} the success probability per trial is therefore
$\Omega(n^{-.0012002})$. The probability that all
$\lceil n^{.002}\rceil$ trials in a round fail is at most
$\exp(-\Omega(n^{.0007998}))$. A union bound over $O(n^{.7800001})$
rounds gives $Z(P)\le n^{2.2495}$ on exit with probability $1-o(1)$
unless we have returned a cycle.

\subsection{Recovering the remaining entries}

We now recover $PW_U P^{\mathsf T}$ after the deletions.
For each column bag $F$, let $Q$ be the restriction of $P$ to the
columns in $F$ and the rows active for $F$. We use the nonnegative
integer matrix $M:=QQ^{\mathsf T}$ to identify the positions needed in
the field product $L:=QW_FQ^{\mathsf T}$. Indeed, $M_{ij}=0$ implies
$L_{ij}=0$, whereas $L_{ij}=0$ can also result from cancellation.

We perform $100\lceil\log_2 n\rceil$ independent repetitions.
In each repetition, we assign each column index $j$ of $M$ independently
and uniformly to one of $2^{\lceil .7498\log_2 n\rceil}$ buckets.
We use vertex numbers for the indices $j$. For each row $i$, each
bucket $B'$, and each $p\in\{0,1,2\}$, we compute the integer
$a_p:=\sum_{j\in B'}(j^p\cdot M_{ij})$ and the field element
$w:=\sum_{j\in B'}L_{ij}$, computing $w$ only once per $i,B'$.
Expanding $M_{ij}$ and interchanging the sums gives
\[
 a_p=\sum_{j\in B'}\Bigl(j^p\cdot\sum_{y\in F}(Q_{iy}\cdot Q_{jy})\Bigr)
 =\sum_{y\in F}\Bigl(Q_{iy}\cdot\sum_{j\in B'}(j^p\cdot Q_{jy})\Bigr).
\]
Thus we aggregate the right factor by bucket before multiplication.
For $w$ we use $QW_F$ on the left and aggregate $Q^{\mathsf T}$ on
the right. Aggregation takes $O((s+n^{.7498})H)$ time per bag and
repetition. By \cref{lem:rect} and the integer implementation in
\cref{sec:products}, the exponent for the products over all bags
before slack is at most $.75001+.75011+.7498=2.24992$.

To identify a unique supported index in $B'$, we use the integer identity
\[
 a_0a_2-a_1^2
 =\tfrac12\sum_{j,k\in B'}\bigl(M_{ij}\cdot M_{ik}\cdot(j-k)^2\bigr).
\]
Indeed, expanding $(j-k)^2$ gives $a_0a_2/2-a_1^2+a_2a_0/2$.
Since each $M_{ij}\ge0$, we have $a_0>0$ and $a_1^2=a_0a_2$ precisely
when exactly one $j\in B'$ satisfies $M_{ij}>0$.
Then $j=a_1/a_0$, $M_{ij}=a_0$, and $L_{ij}=w$. We store the pair
$(M_{ij},L_{ij})$ once for each recovered $j$ in a dictionary for row $i$.
We compare the sum of the stored multiplicities with
$(Q(Q^{\mathsf T}\mathbf 1))_i$. Equality certifies that every $j$ with
$M_{ij}>0$ has been recovered, since each missing $j$ would contribute
a positive integer.

If row $i$ has at most $n^{.7497}$ supported indices, a given supported
$j$ collides with another in a repetition with probability at most
$n^{.7497}/n^{.7498}=n^{-.0001}$. For sufficiently large $n$ we have $n^{-.0001}\le1/2$. Thus a union bound over at most $n^3$ positions across
the bags gives complete recovery of all such rows with probability
$1-o(1)$. Since the ordered support over all bags is at most $2Z(P)$,
when $Z(P)\le n^{2.2495}$ and every row with at most $n^{.7497}$
supported indices has been recovered, the number of incomplete rows is at most $2n^{2.2495}/n^{.7497}=2n^{1.4998}$.

We abort if more than $2n^{1.4998}$ rows are incomplete. Otherwise
we discard the partial values in each incomplete row and compute the
corresponding rows of $L$ directly. We group the rows in batches of
$\lceil n^{.6}\rceil$ per bag, padding the last batch. There are
$O(n^{1.4998-.6}+t)$ batches. Since the other outer dimension is at
most $s$ and the middle dimension at most $H$, \cref{lem:rect}
gives total exponent at most
$\max\{1.4998,.75001+.6\}+.75011=2.24991$ before slack.
Summing $L$ over the bags and adding the changes in \cref{eq:loss}
and the contributions from \cref{lem:large} gives $A_U W_U A_U$ on
nonedges. The tests using $M$ are independent of the weights.

\section{Evaluating the polynomial in two steps}\label{sec:combine}

We first evaluate $\sq(B)$ for \cref{eq:split} and compute
$A_B W_B A_B$ on $E(B)$. We then apply \cref{lem:poly} with $B,D$
in the roles of $R,C$ to obtain $\sq(V)$.
The next lemma recovers a whole product from its nonedge entries
when few columns in each row correspond to neighbors.

\begin{lemma}\label{lem:complete}
Let $X,Y,Z\subseteq V$ and let $M:=A_{X,Y}W_Y A_{Y,Z}$.
Suppose $M_{xz}$ is known for every nonedge $xz$ with
$(x,z)\in X\times Z$ and $d_Z(x)=O(n^{.99997})$ for $x\in X$.
We can compute all of $M$ in time $\soft(n^{2.249993+\lambda})$
with failure probability $o(1)$. The procedure detects any failure.
\end{lemma}
\begin{proof}
For each $x\in X$, let $I_x:=N[x]\cap Z$, so that $I_x$ includes
the diagonal position when $x\in Z$. We perform
$100\lceil\log_2 n\rceil$ independent repetitions.
In each repetition we assign each $z\in Z$ independently and uniformly
to one of $2^{\lceil .99999\log_2 n\rceil}$ buckets.
For each bucket $B'$, we aggregate the columns of $A_{Y,Z}$ in $B'$
and multiply by $A_{X,Y}W_Y$. For each $x\in X$, subtracting the
known entries gives
\[
 \sum_{z\in B'} M_{xz}-\sum_{z\in B'\setminus I_x}M_{xz}
 =\sum_{z\in B'\cap I_x}M_{xz}.
\]
We obtain $|B'\cap I_x|$ and the indices in $B'\cap I_x$ from $A$.
Thus when $B'\cap I_x=\{z\}$ we recover $M_{xz}$, even if $M_{xz}=0$.

For any $z\in I_x$, the probability of a collision within $I_x$ is
at most $(|I_x|-1)/n^{.99999}=O(n^{-.00002})$, hence at most $1/2$
for sufficiently large $n$. We abort if any position remains unknown.
A union bound over at most $n^2$ positions gives failure probability
at most $n^2 2^{-100\lceil\log_2 n\rceil}=o(1)$.
Aggregation, subtraction, and counting cost $O(n^2)$ per repetition.
By \cref{lem:rect}, the product exponent before slack is at most
$\psi(1,1,.99999)=1+.99999+1/(4\cdot .99999)<2.249993$.
\end{proof}

\subsection{The inner partition}

We compute $\sq(B)$ and the edge entries of $A_B W_B A_B$ for
$B=R\mathbin{\dot\cup}C$ using \cref{eq:blocks}.
In each product we split every index set meeting $J$ into its
intersection with $J$ and its complement in the index set.
We compute the full product for each piece with at least one index
restricted to $J$. Since $|J|=O(n^{1-\eta})$, permutation symmetry
and \cref{lem:rect} bound the exponent before slack by
\begin{equation}\label{eq:exception}
 \psi(1,1,1-\eta)=2-\eta+\frac1{4(1-\eta)}<2.25-.7\eta .
\end{equation}
We now consider the pieces with all indices in $B\setminus J$.
In particular, the indices of $R$ in \cref{eq:blocks} now range over
$R_0$. We repeat each computation with squared weights when needed
for $b_{uv}$.

For $M_R$, the three levels $g,h,l$ are at most $.510$.
For $M_C,L$, the middle vertex and an endpoint lie in $C$, so
$\min\{h,l\}\ge .510$ after ordering $g\le l$.
For $Z$, the middle vertex lies in $R_0$ and both endpoints in $C$,
so $h\le .510\le g\le l$. Thus \cref{eq:ranges} covers $M_R,M_C,L,Z$.
We sum the nonedge entries from \cref{sec:products,sec:critical}
over the middle levels $h$ for each pair of endpoint levels $g,l$.
Since the maximum degree in $B\setminus J$ is $O(n^{.8755+\eta})$,
we may apply \cref{lem:complete} to each of $M_R,M_C,L,Z$.

For $Y$ and a nonedge $zu$ with $z\in R_0$ and $u\in C$, we need
$\wt(N_{R_0}(z)\cap N(u))$. For each bag $F\subseteq C$ and
$z\in R_0$ we use the list $Y_{F,z}:=N_{R_0}(z)$ in \cref{lem:bags}.
The $O(n^{1.755+\eta})$ ordered edges of $R_0$ occur once per bag,
and $C$ has $O(n^{.490+\lambda})$ bags. Thus the time for nonedge
entries is $\soft(n^{2.245+\eta+\lambda})$.
We again use \cref{lem:complete} to recover the edge entries of $Y$.
For $W$ we need only the entries on $E(R_0)$. Summing the weights
of the smaller neighborhoods in the bags of $C$ as in \cref{sec:bags}
takes $\soft(n^{2.245+\eta+\lambda})$ time.

We now include the pieces involving $J$ computed using \cref{eq:exception}.
By \cref{lem:poly,eq:usum,eq:vsum} we obtain $\sq(B)$.
Splitting the middle vertices of $A_B W_B A_B$ into $R$ and $C$ gives
\[
 (A_B W_B A_B)_{R,R}=M_R+W,\qquad
 (A_B W_B A_B)_{R,C}=Y+L,\qquad
 (A_B W_B A_B)_{C,C}=M_C+Z .
\]
Thus the entries of $W$ on $E(R)$ suffice to store $A_B W_B A_B$
on $E(B)$.

\subsection{The outer partition}

We extend the evaluation of $\sq(B)$ to $\sq(V)$ by applying
\cref{lem:poly} to $V=B\mathbin{\dot\cup}D$.
In \cref{eq:blocks,eq:correction} we now use $B,D$ in place of $R,C$,
respectively. In particular, $M_R=A_B W_B A_B$ and $S_b=N_D(b)$
for $b\in B$. We retain $S=\bigcup_{h>.9999}V_h\subseteq D$ from
\cref{eq:split}. Let $q$ and $q_S$ be the numbers of bags in $D$
and $S$, respectively.

We already have $p_0=\sq(B)$ and $M_R$ on $E(B)$.
Multiplying rows by $A_D$ as in \cref{sec:bags} gives $M_C,L$ in
full, so we obtain every $T_{bu}$ and $f(S_b)$. For $W$ on $E(B)$
we sum the weights of the smaller neighborhoods in the bags of $D$.
For $Y,Z$ on nonedges we use \cref{lem:bags} with $Y_{F,z}:=N_B(z)$
for each bag $F\subseteq D$ and $z\in V\setminus F$.
The total time is $\soft(n^2(1+q))$.
By \cref{eq:p1,eq:p2,eq:p3,eq:vsum} we need only compute the sum
of the terms $x_ax_b U_{ab}$ over $\vec E(B)$.

For $U_{ab}(D\setminus S)$, we use the expression involving $Y_{bu}$
in \cref{eq:usum}. Since $d_{D\setminus S}(b)=O(n^{.99997})$ for
$b\in B\setminus J$ by \cref{sec:levels}, we apply \cref{lem:complete}
to $Y$ on $(B\setminus J)\times(D\setminus S)$ with middle set $B$.
For $b\in J$ we compute $Y$ on $J\times(D\setminus S)$ by
\cref{eq:exception}.

For $U_{ab}(S)$ we use the definition
$U_{ab}(S)=\sum_{u\in(S_b\setminus S_a)\cap S}(x_u\cdot T_{bu})$.
For each bag $F\subseteq D$ we apply \cref{lem:compare} to all
edges of $G$ in total time $\soft(n^2(1+q))$ over the bags.
For each $v\in V$, let $\sigma_F(v):=\wt(N_F(v))$.
Let $E'\subseteq S$ and $F\subseteq D$ be bags. We compute the
contribution from $u\in E'$ and from vertices of $F$ in
$T_{bu}=\wt(S_b\setminus N[u])$. If $F=E'$, the contribution vanishes
since $F\subseteq N[u]$. Otherwise, for $u\in E'\cap S_b$, the edge
$bu$ implies that $N_F(b)$ and $N_F(u)$ are nested. Hence
\[
 \wt((S_b\setminus N[u])\cap F)=
 \begin{cases}
 \sigma_F(b)-\sigma_F(u) & d_F(b)>d_F(u),\\
 0 & d_F(b)\le d_F(u).
 \end{cases}
\]

We order $E'$ by increasing $d_F(u)$, breaking ties by vertex number.
For each $v\in B$ we store prefix sums of $x_u$ and $x_u\sigma_F(u)$
over $u\in N_{E'}(v)$ in the order of $E'$.
For $(a,b)\in\vec E(B)$ with $d_{E'}(b)\le d_{E'}(a)$, nesting gives
$N_{E'}(b)\subseteq N_{E'}(a)$, so $E'$ contributes zero.
Otherwise $N_{E'}(a)\subseteq N_{E'}(b)$. Let
$I_{ab}:=\{u\in E'\cap(S_b\setminus S_a):d_F(u)<d_F(b)\}$.
Subtracting the prefixes for $a$ from the prefixes for $b$ at the
cut $d_F(u)<d_F(b)$ gives $\sum_{u\in I_{ab}}x_u$ and
$\sum_{u\in I_{ab}}(x_u\cdot\sigma_F(u))$.
Thus we obtain the contribution from $E',F$ as
\[
 \sum_{u\in I_{ab}}\bigl(x_u\cdot(\sigma_F(b)-\sigma_F(u))\bigr)
 =\sigma_F(b)\sum_{u\in I_{ab}}x_u-\sum_{u\in I_{ab}}(x_u\cdot\sigma_F(u)).
\]
Summing over $E',F$ gives $U_{ab}(S)$.

For each $F$ the sizes of the bags $E'\subseteq S$ sum to at most
$n$, so prefix preparation costs $\soft(n^2(1+q))$ in total.
Processing all ordered edges, including edges incident with $J$, costs
$\soft(n^2(1+q)(1+q_S))=\soft(n^{2.2491+2\lambda})$
by \cref{eq:split}. Since $U_{ab}=U_{ab}(D\setminus S)+U_{ab}(S)$,
we have evaluated \cref{eq:usum} and hence $\sq(V)$.

\section{Finding a cycle}\label{sec:finish}

We prove \cref{thm:main} by reducing the search for an induced $C_4$
to $O(\log n)$ evaluations of $\sq(V)$. We first give the time and
success guarantees needed when the weight vectors are chosen adaptively.
We then show how to recover a monomial of $\sq(V)$.

\subsection{Preparing the evaluations}

The next lemma allows the choice of each weight vector to depend on
earlier evaluations of $\sq(V)$. We make all random choices for the
evaluation algorithm before receiving any weights.

\begin{lemma}\label{lem:prepare}
There is a randomized preparation procedure that, with probability
at least $15/16$, finds an induced $C_4$ or gives an exact evaluation
of $\sq(V)$ for every vector in $\F^V$. Preparation and $O(\log n)$
adaptively chosen evaluations together take $\soft(n^{2.25-.6\eta})$
time on every run. A combinatorial version takes $\soft(n^{5/2})$
time on every run with the same success probability.
\end{lemma}
\begin{proof}
The partition of \cref{sec:levels}, the
deletions from $P$ in \cref{sec:critical}, and the tests for completing
rows in \cref{sec:critical,sec:combine} depend only on $G$ and the
random bits used for preparation. In particular, we can store the
unweighted blocks $M,N$ of \cref{eq:loss} within the cost of forming
the products and recompute \cref{eq:loss} for each weight vector.

We first justify the time bounds on every run. For \cref{lem:comb},
we allow $n^2r$ wedges, $2n^2r$ reports from $D_a\triangle D_b$,
and $n^2r$ reports from $S_a\triangle S_b$, where $r=\lceil\sqrt n\rceil$.
We abort if any budget is exceeded. By the charging argument in
\cref{lem:comb}, no budget is exceeded when $\capn(R)\le r$.
Every accepted bag has size at least $r/2048$, so $q\le2048n/r$.
Thus $O(\log n)$ evaluations take $\soft(n^{5/2})$ time on every
run, and preparation fails with probability at most $1/64$ by
\cref{lem:peel}.

For the faster algorithm, constructing the partition in \cref{sec:levels}
takes $\soft(n^{2.02})$ time. For noncritical triples, \cref{lem:large,lem:shapes}
give exponents at most $2.25-\beta+2\eta$ and $2.249999999+4\lambda$,
respectively. For critical triples, the exponents in \cref{sec:critical}
are below $2.24999$ including multiplication slack. In \cref{sec:combine}
the maximum exponent is at most $2.25-.7\eta+\lambda$ by
\cref{eq:exception}. Substitution of $\beta=10^{-10}$, $\eta=10^{-12}$,
and $\lambda=10^{-14}$ bounds each exponent by $2.25-.6\eta$.
Since the number of level triples is constant, $O(\log n)$ evaluations
take $\soft(n^{2.25-.6\eta})$ time whenever the size bounds hold.

To enforce the bounds on every run, we check sizes before using them
to allocate work and abort on any failed check. Quadratic scans suffice
to check bag sizes and counts in \cref{eq:level}, closed degrees before
the call to \cref{lem:catalogue} with $r=3$, the size of $J$, and the
degrees between levels after marking. Let $m_0:=1+1/\lambda$ be the
number of levels. We may use $C_0:=2048+16m_0$ as the constant in
\cref{eq:level,eq:clique} after merging. Indeed, initially the codegree
and bag size bounds have constant four and the bag count has constant
$2048$. At most $2m_0$ calls contribute additional classes at any level,
each with codegree at most $4n^h$ and clique number at most $n^h$
at its assigned level $h$.

For the first additions to $J$ at level $h$, \cref{eq:moment} with
$\capn(U_h)\le4n^h$ and $K=8n^{d(h)+\eta}$ bounds the number of
exceptions by
\[
 \frac{128n^{2+h}+256n^{1+2d(h)+2\eta}}{n^{2d(h)+4\eta}}
 \le384n^{1-2\eta}.
\]
For the subsequent marking step, Cauchy--Schwarz applied to
\cref{eq:moment} gives a factor at most
$\sqrt{32C_0+4C_0^2}\le8C_0$ in each incidence bound in
\cref{sec:levels}. Counting both sides for $g,h\le .751$ and one side
for $g\le .751<h\le .9999$, we can therefore abort if
$|J|>(384m_0+24C_0m_0^2)n^{1-\eta}$.

In \cref{sec:critical}, we check the maximum degree, maximum bag size,
and bag count in $U$ against $\lceil n^{.6250001}\rceil$,
$\lceil n^{.2500001}\rceil$, and $2n^{.75001}$, respectively.
By \cref{eq:level,eq:k} and the slack in the exponents, all three
checks pass for sufficiently large $n$ on successful preparation.
Before comparing pairs in a sampled common neighborhood $N(x)\cap N(c)$,
we check $|N(x)\cap N(c)|\le\lceil n^{.2500001}\rceil$.
By \cref{eq:heavy}, every deletion step removes at least $n^{.845}$
ones, irrespective of earlier random choices. We limit each round to
$\lceil n^{.002}\rceil$ trials and check the bound $2n^{1.4998}$ on
incomplete rows before dense multiplication. We check the active
dimensions as we form the lists of rows. These checks bound the work
on every run by $\soft(n^{2.25-.6\eta})$ without computing $\cl(U)$
or $Z(P)$ in advance.

We next bound the probability of failure in preparation.
Conditional on success in \cref{lem:peel} and all earlier calls to
\cref{lem:catalogue}, the next call to \cref{lem:catalogue} fails with
probability $n^{-\omega(1)}$. There are at most $2m_0$ calls.
In \cref{sec:critical} the probability of ending a round with no
success while $Z(P)>n^{2.2495}$ is bounded conditional on the history
at the start of the round by \cref{lem:success} and its application.
For both recovery procedures, conditional on the incoming matrix,
the probability of missing an index requiring isolation is at most
$2^{-100\lceil\log_2 n\rceil}\le n^{-100}$.
There are at most $n^3$ such indices per call and $O(m_0^3)$ calls.
A union bound over the partition, deletion rounds, and recovery
procedures gives failure probability at most $1/64+o(1)$.

Let $n_0$ be sufficiently large that the size estimates used in
\cref{sec:levels,sec:products,sec:critical,sec:combine} hold and the
failure probability is at most $1/16$ for $n\ge n_0$. For $n<n_0$
we test all four-sets directly and return a cycle if one exists.
Otherwise $\sq(V)$ is identically zero. The work for $n<n_0$ affects
only the constant in the time bound. For $n\ge n_0$, successful preparation either returns an
induced cycle or gives exact evaluations of $\sq(V)$ simultaneously
for all weight vectors. In particular the guarantee holds for weights
chosen using earlier evaluations.
\end{proof}

\subsection{Recovering four vertices}

We now prove \cref{thm:main}. We find a nonzero Boolean evaluation of
$\sq(V)$ and then recover the vertices of a single monomial by taking
differences of evaluations.

\mainresult*
\begin{proof}
We use the preparation procedure of \cref{lem:prepare}, choosing
the combinatorial version for the $\soft(n^{5/2})$ bound.
Suppose the preparation in \cref{lem:prepare} succeeds without
returning a cycle. By \cref{sec:poly}, $\sq(V)$ has a distinct
monomial with coefficient one for each induced $C_4$ in $G$.
Hence $\sq(V)$ is nonzero as a polynomial if and only if $G$
contains an induced $C_4$.

We first show that a nonzero multilinear polynomial $\varphi$ over $\F$
of degree at most $d$ is nonzero on independent uniform Boolean inputs
with probability at least $2^{-d}$. For a nonzero constant the probability
is one. Otherwise let $x_v$ be a variable occurring in $\varphi$.
By multilinearity we can express $\varphi=x_v g+h$ for polynomials
$g,h$ independent of $x_v$.
Then $g$ is nonzero of degree at most $d-1$. By induction the probability
that $g$ evaluates to a nonzero value is at least $2^{-(d-1)}$.
For every such assignment the two values $h$ and $g+h$ differ, so at
least one is nonzero. Independence of the bit for $v$ gives the lower
bound $2^{-(d-1)}/2=2^{-d}$.

We evaluate $\sq(V)$ at $24$ fresh independent uniform Boolean vectors.
If every value is zero, we report that no induced $C_4$ exists.
For a graph containing an induced $C_4$, the probability of all $24$
values vanishing is at most $(1-2^{-4})^{24}=(15/16)^{24}$.

Suppose we have found $z\in\{0,1\}^V$ with $\sq(V)(z)\ne0$.
We maintain a set $I$ of selected vertices, initially empty.
For each $I\subseteq V$, define the mixed derivative
$f_I:=\bigl(\prod_{v\in I}\partial/\partial x_v\bigr)\sq(V)$.
By multilinearity, $f_I$ is the sum of the monomials of $\sq(V)$
containing every variable indexed by $I$, with those variables removed.
Our invariant is $f_I(z)\ne0$. For $|I|<4$, $f_I$ is homogeneous of
positive degree $4-|I|$.

For each $i\in\{0,\ldots,n\}$, let $z^{(i)}$ agree with $z$ on
vertices $1,\ldots,i$ and be zero elsewhere. Since
$f_I(z^{(0)})=0$ and $f_I(z^{(n)})\ne0$, we maintain indices $l<r$
with $f_I(z^{(l)})=0$ and $f_I(z^{(r)})\ne0$, starting with $l=0,r=n$.
At the midpoint $m:=\lfloor(l+r)/2\rfloor$ we replace $l$ by $m$
if $f_I(z^{(m)})=0$ and $r$ by $m$ otherwise. Hence after at most
$\lceil\log_2 n\rceil$ tests we have $r=l+1$.
Since $f_I(z^{(l)})\ne f_I(z^{(r)})$ and $r=l+1$, the two points
differ at coordinate $r$, so $z_r=1$. Moreover $r\notin I$, since
$f_I$ is independent of the variables indexed by $I$. Multilinearity now gives
\[
 f_{I\cup\{r\}}(z^{(l)})
 = f_I(z^{(r)})-f_I(z^{(l)})=f_I(z^{(r)})\ne0.
\]
Hence replacing $I$ by $I\cup\{r\}$ and $z$ by $z^{(l)}$ preserves
$f_I(z)\ne0$. When $|I|=4$, $f_I$ is the coefficient of
$\prod_{v\in I}x_v$ in $\sq(V)$. Since $f_I\ne0$, we have
$G[I]\simeq C_4$. We find a cyclic order of $I$ and verify all six
pairs in $A$ before returning the cycle.

For the evaluation cost, each differentiation in $x_v$ amounts to
subtracting the value at $x_v=0$ from the value at $x_v=1$.
Consequently one evaluation of $f_I$ uses at most $2^{|I|}\le16$
evaluations of $\sq(V)$. We perform at most four binary searches,
aborting if a required invariant or the final check fails. Thus
$O(\log n)$ evaluations suffice on every run. The combinatorial time
is $\soft(n^{5/2})$. Since $.6\eta>10^{-15}$, the other running time
is $\soft(n^{2.25-.6\eta})=O(n^{9/4-10^{-15}})$.

Finally, on a positive input, either algorithm fails with probability
at most $1/16+(15/16)^{24}<1/3$. On every input, the check in $A$
ensures that any returned cycle is induced. Thus both algorithms
always answer correctly on negative inputs.
\end{proof}

\end{document}